\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\begin{document}
\begin{center}
{\Large\bfseries Recovering a moment exponent from endpoint mass\\[4pt]
in coupled averaging}\\[9pt]
Atsuo Sadahiro\\[3pt]
{\small 2 January 2027 \quad Version 1}
\end{center}
\begin{abstract}
Two expected values must be nonpositive at a common control, but their evaluation times may differ. We constrain the normalized time difference by a moment budget and ask when the first feasible horizon agrees with that under an almost sure cap. A positive multiplier reduces the two inequalities to a scalar moment problem. We bound how fast the supporting contact can move along the first feasible horizon. Under curvature and motion bounds, the saturation exponent increases strictly with the budget. Crossing the boundary gives a quadratic improvement in the horizon and a linear increase in endpoint mass. At a fixed interior budget, positive endpoint mass in an optimal law at the first horizon determines the exponent uniquely. Zero mass leaves an interval of possibilities. We use this distinction to construct confidence intervals from independent binary observations, including labels with bounded classification errors. For feasible laws near the first horizon, a window probability has a sharp square-root error bound on the mixed branch. We give a uniform support gap and characterize what certified horizon brackets reveal about the unknown exponent. Near saturation, adding a fixed larger budget gives a linear rate for a specified family of horizon brackets. With additional cost assumptions, we characterize when advance information and the option to withdraw reduce worst-case loss.
\end{abstract}

\section{Introduction}
Suppose that two tests use the same control but average over possibly different times. If every pair of times must be close, a deterministic offset may be optimal. If proximity is required only on average, an occasional large offset may advance the first feasible time. Can the frequency of the largest possible offset tell us which constraint produced the optimum?

Two changes occur together. The supporting line of a scalar moment problem changes with the exponent. The horizon at which that line is evaluated also moves. A calculation at a frozen horizon need not give a comparison of the observed optimizing laws. Our main result bounds the motion of the contact point and controls both changes.

We give the hypotheses and conclusions in Section~\ref{model}. The proof starts with a multiplier in the dual cone of the sign constraints. It then uses a second dual object, a line supporting the attainable moment and loss pairs. The same line determines the saturation boundary, the order of separation and the response of the endpoint probability.

\newpage
\paragraph{Relation to prior work.}
Winkler~\cite{winkler} studies extreme points of moment sets. Bertsimas and Popescu~\cite{bp} formulate sharp probability bounds as optimization problems under moment information. Concavification also appears in Bayesian persuasion~\cite{kg} (Corollary 2), where distributions of posterior beliefs are constrained by their mean. We use the elementary one-dimensional supporting-line construction explicitly. The specific issues here are the reduction from two time variables and the derivative estimates along the implicit feasibility threshold.

Chan and Kaw~\cite{ck} recover constraint coefficients and costs from an observed decision in linear optimization. In our inverse problem a scalar probability from the optimizing law identifies a nonlinear constraint parameter only on the positive-mass branch.

Our statistical question concerns a sequence of Bernoulli observations with an exact zero region. Gretta and Price~\cite{gp} study search with ordered coin probabilities around an interior target. Here the event itself rules out an entire exponent range. Our stopping rule uses that one-sided implication and a bound on the probability of missing an event. We make no assertion of optimality among general sequential procedures.

\paragraph{Fixed and moving contacts.}
After reflection of the horizontal coordinate, the graph and terminal chord in Lemma~\ref{contact} have the envelope geometry described by Udell and Boyd~\cite{ub} for a sigmoidal function. That construction applies at each fixed horizon. To compare endpoint masses at different exponents, we also need the sign of the contact derivative after the horizon has adjusted to feasibility. The factor $k$ in Theorem~\ref{main} controls this adjustment.

\paragraph{Relation to the author's earlier work.}
The moving boundary in~\cite{p1} concerns equal values of competing maximizers in uniform approximation. Here the unknown is the exponent of a moment constraint. The closest precursor is the author's research record~\cite{record}. Its Theorem 122 gives the scalar reduction, Theorems 126 and 128 study the threshold and its inverse for a kernel family, and Theorems 129 and 134 give the switch expansion and endpoint inversion for a specific differentiated mixture. Its Theorem 136 provides a first-hit design. We include the reduction and contact argument to make the dependence on the assumptions explicit.

Our contribution is to control the moving optimizer over a class specified directly by bounds on $F$ and its derivatives. In particular, the same hypotheses control both the motion with budget and the sign of the mass derivative with exponent. We then quantify what survives when only a feasible law near the optimum is available. Theorem~\ref{uniform} gives a support gap uniform in the exponent, and Proposition~\ref{sharp} gives the matching order for the window error at each fixed mixed point.

\newpage
\paragraph{Which observations identify the exponent?}
The answer depends on when data are collected. At the first feasible horizon an endpoint hit identifies the mixed branch. At a slightly later time the same optimizer can be approximated by laws with no endpoint mass. The observation must then include a window near the endpoint, and the size of the time error matters.

\subsection*{Guide to the results}
\noindent\textbf{The structural result (Sections~\ref{model}--\ref{massinverse}).}
Theorem~\ref{main} concerns the exact optimizing law. Lemmas~\ref{cone} and~\ref{contact} reduce the problem to a supporting line. Lemma~\ref{gap} controls the moving contact, and Proposition~\ref{orders} explains why the mass detects the switch at first order even though the horizon changes only at second order.

\noindent\textbf{Statistical recovery (Sections~\ref{trials}--\ref{joint}).}
Theorem~\ref{sample} assumes independent exact trials. For near-optimal laws, use Theorems~\ref{robust} and~\ref{uniform} with a certified horizon tolerance. Theorem~\ref{jointset} combines two coverage guarantees. Proposition~\ref{common} shows what additional trials at a single horizon can leave unresolved.

\noindent\textbf{Choosing budgets (Sections~\ref{spacing}--\ref{minimax}).}
Theorem~\ref{spacinglaw} gives a local comparison for two specified brackets. Theorem~\ref{width} takes the worst case over bracket positions on a prior interval. Neither result needs a tariff.

\noindent\textbf{Applications to allocation (Sections~\ref{allocation}--\ref{withdraw}).}
Theorem~\ref{concentrate} adds concavity of the horizon curves. Later results introduce a precision law, cost uncertainty and information available before allocation. Theorems~\ref{equalreg}--\ref{withdrawal} require further curvature and price conditions. The appendix is a separate conditional example.

\subsection*{Related methods and limits of comparison}
In super-resolution, Fern\'andez-Granda~\cite{fg} (Theorem 1.2) controls local amplitude errors and distance-weighted mass for separated sources from noisy low-pass data. Our error parameter is excess time above feasibility. The two zeros of the supporting-line gap can approach one another, which is why the dependence on the window threshold is explicit.

Donoho~\cite{donoho} relates statistical estimation and optimal recovery through a modulus of continuity. Our modulus in Theorem~\ref{width} uses a nonlinear map from an exponent to a vector of horizons. It gives the exact compatible diameter for deterministic brackets. It does not give a Gaussian minimax risk.

Finally, the ratio test in Theorem~\ref{precisionchoice} is an instance of the classical fractional programming principle discussed by Dinkelbach~\cite{dink}. The model supplies the denominator through the two-group resource calculation. The purchase and withdrawal boundaries depend on that calculation and on the timing of the decision.

\newpage
\section{Model and main result}\label{model}
Let $0<u<v$ and $I$ be a compact interval. Let $F$ be $C^6$ on a neighborhood of $[0,v]\times I$ and put $G=F_t$. At horizon $h$ take any jointly distributed $S,T$ in $[0,h]$ and a deterministic $\mu\in I$. Require
\begin{equation}\label{sign}
 \E F(S,\mu)\le0,\qquad \E G(T,\mu)\le0 .
\end{equation}
For $0\le x\le1$ and $1\le p<\infty$, impose $\E|S-T|^p\le(hx)^p$. The cap $p=\infty$ requires $|S-T|\le hx$ almost surely. Write $h_p(x)$ for the first feasible horizon and $H(x)=h_\infty(x)$. Feasibility is preserved on increasing $h$.

\paragraph{Sign conditions.}
Assume throughout the rectangle that
\[
 |G|\le L,\quad 0<m\le-G_t\le K,\quad F_\mu\le-A<0,\quad
 0<G_\mu\le B_0,\qquad D_0=Am/B_0-L>0 .
\]
For every $h\in[u,v]$ assume that $G(h,Y(h))=0$ has an interior solution. Write $f(h,a)=F(h(1-a),Y(h))$ and impose
\[
 f(u,1)=0,\qquad f(v,0)=0 .
\]
Thus two scalar equations determine the horizon endpoints.

\subsection*{Notation for the inverse problem}
\begin{center}
\begin{tabular}{ll}
Symbol & Interpretation\\ \hline
$Z=|S-T|/h$ & Normalized displacement on $[0,1]$\\
$x$ & Budget for the normalized displacement\\
$p$ & Moment exponent to be inferred\\
$h_p(x)$ & Earliest feasible horizon under the moment constraint\\
$H(x)$ & Earliest feasible horizon under the cap\\
$p_*(x)$ & Smallest exponent giving the cap horizon\\
$\pi(x,p)$ & Probability of $Z=1$ at the first horizon\\
$y$ & Window threshold in $\Pr(Z\ge y)$, with $x<y<1$
\end{tabular}
\end{center}
For instance, when the first-horizon mass is zero at a given interior budget, the entire range $p\ge p_*(x)$ is compatible. A larger budget can move the same exponent onto the mixed branch. This is why Sections~\ref{spacing} and~\ref{minimax} vary the budget while holding the exponent fixed.

The design sections use $b$ for a budget and $h_b(p)$ for the same horizon as a function of the exponent. In the two-group applications, $A(t)$ and $B(t)$ are required resources at target width $t$. There $Z(t)$ denotes their product divided by their sum. The scalar $q$ in Section~\ref{precision} and subsequent sections denotes signal precision.

\newpage
\paragraph{Shape and motion conditions.}
For $0\le a\le1$, $u\le h\le v$, set
\[
 B(a,h)=\int_0^1 -G_t(h(1-ar),Y(h))\dd r,\qquad
 b(a,h)=\partial_a\log B(a,h).
\]
The $h$ derivative below includes motion of $Y$. Assume $a b(a,h)$ increases strictly in $a$ and, for all $a,z\in[0,1]$,
\[
 0<l\le b(a,h)\le M<1,\quad B_{aa}(a,h)/B(z,h)\ge-c,\quad
 0\le b_h(a,h)\le J .
\]
Take $c\ge0$. Define
\[
 \gamma=\frac{(1-M)l-c}{3},\quad
 \tau=\exp(M)-1+M/2,\quad V=\frac{v^2 K(1+M/2)}{D_0}.
\]
Require $\gamma>0$ and $k=3JV/(4\gamma)<1$. These sufficient conditions are explicit in $F$ and the parameter interval. In particular they do not involve the unknown optimizing distribution.

\begin{theorem}\label{main}
For every $0<x<1$ there is a unique threshold $p_*(x)$ such that
\[
 h_p(x)=H(x)\quad\Longleftrightarrow\quad p\ge p_*(x).
\]
The threshold has positive derivative and maps $(0,1)$ onto $(2,P)$, where $P=2+b(1,u)$. Fix $2<p<P$ and put $d=p_*^{-1}(p)$. At the first horizon the normalized displacement $|S-T|/h$ is deterministic for $0<x\le d$. For $d<x<1$ it has support $\{a,1\}$ with $0<a<x$ and
\[
 0\le a_x\le k,\qquad
 \pi(x,p)=\Pr(|S-T|=h)=\frac{x^p-a^p}{1-a^p}.
\]
At fixed $x\in(0,1)$ this probability decreases strictly from $x^2$ to zero as $p$ increases from $2$ to $p_*(x)$, then stays zero. At fixed $2<p<P$ the horizon gap grows quadratically to the right of $d$, whereas $\pi$ grows linearly.
\end{theorem}
For $1\le p\le2$ the endpoint chord gives mass $x^p$, including $x^2$ at $p=2$ (Lemma~\ref{contact}). The two boundary budgets are exceptional: $h_p(0)=v$ and $h_p(1)=u$ for every $p$. The inverse assertion concerns the optimizing law at the first horizon.

\newpage
\section{The two dual certificates}\label{certificates}
\begin{lemma}\label{cone}
For $h\in[u,v]$ feasibility is equivalent to $\Psi(h,x,p)\le0$, where
\[
 \Psi(h,x,p)=\min\{\E f(h,Z):0\le Z\le1,\ \E Z^p\le x^p\}.
\]
For the cap impose $Z\le x$. At the first horizon every feasible law has $\mu=Y(h)$ and $T=h$ almost surely.
\end{lemma}
\begin{proof}
If $\mu>Y(h)$, the second inequality in \eqref{sign} fails. Otherwise select $\lambda$ strictly between $L/m$ and $A/B_0$. The vector $(1,\lambda)$ belongs to the positive dual cone. For $z=|s-t|/h$, the inequality $|s-h(1-z)|\le h-t$ gives
\[
\begin{aligned}
 F(s,\mu)+\lambda G(t,\mu)
 &\ge F(s,Y)+\lambda G(t,Y)+(A-\lambda B_0)(Y-\mu)\\
 &\ge f(h,z)+(\lambda m-L)(h-t)+(A-\lambda B_0)(Y-\mu).
\end{aligned}
\]
Average to get necessity. Conversely set $\mu=Y$, $T=h$ and $S=h(1-Z)$. The minimum exists by compactness of the convex hull of the cost and response curve.

Since $Y'=-G_t/G_\mu\ge m/B_0$, we have $f_h\le-D_0$. Also
\[
 \mathcal L(h,a)=f(h,0)-f(h,a),\qquad
 \mathcal L_a=h^2aB(a,h).
\]
Thus $f$ decreases strictly in $a$. The minimum at $u$ is nonnegative and that at $v$ nonpositive. The minimum depends continuously on $h$ and decreases at rate at least $D_0$ because the reduced laws are independent of $h$. No earlier horizon can work: at $u$ equality in the dual bound forces $T=u$, which a law supported on a shorter interval cannot achieve. Consequently the first horizon is the unique zero, and equality forces both nonnegative slack terms to vanish.
\end{proof}

The cap equation is $f(H(x),x)=0$. With $D(a,h)=-f_h(h,a)$,
\[
 H'(x)=-H(x)^2 xB(x,H(x))/D(x,H(x)),\qquad |H'|\le V .
\]

\newpage
\begin{lemma}\label{contact}
Fix $h$ and $0<x<1$. Constant displacement maximizes expected loss if and only if the tangent to $K_p(z)=\mathcal L(h,z^{1/p})$ at $q=x^p$ lies on or above the point $(1,K_p(1))$. Equality in this test occurs at $p=2+s$ with a unique $s\in(0,M)$ satisfying
\begin{equation}\label{eq}
 \mathcal F(s,x,h)=\int_x^1 r\left[(r/x)^s-\frac{B(r,h)}{B(x,h)}\right]\dd r=0 .
\end{equation}
\end{lemma}
\begin{proof}
An optimum uses the full mean cost $q$ by strict increase. The upper boundary of the convex hull of the graph is its least concave majorant. Any affine majorant bounds expected loss by its value at $q$, and a mixture of contacts attains this value when $q$ lies between them.

At $z=a^p$ the curvature sign is that of $a b(a,h)-(p-2)$. For $p\le2$ the graph is strictly convex and the endpoint chord applies. For $p>2$ it is either concave throughout or strictly concave followed by strictly convex. In the latter case
\[
 J_p(z)=K_p(z)+(1-z)K_p'(z)-K_p(1)
\]
starts at positive infinity, since $K_p'(a^p)=h^2 B(a,h)a^{2-p}/p$. It decreases and then increases to zero by $J_p'=(1-z)K_p''$. Its unique interior zero lies in the strictly concave part. The majorant follows the graph up to that zero and then its tangent to 1. The tangent dominates the concave part by concavity and the remaining convex part by comparison at both ends. These strict inequalities also ensure uniqueness of the cost law, including at the switch.

Now $J_p(x^p)=h^2B(x,h)\mathcal F(p-2,x,h)$. The integral is strictly increasing in $s$ and negative at zero. At $s=M$ it is positive since
$\log(B(r,h)/B(x,h))\le M(r-x)<M\log(r/x)$ for $r>x$. This proves the test.
\end{proof}

\paragraph{Moment dual cone.}
At fixed $h,p$ let $\mathcal C$ be the conic hull of $(1,z,K_p(z))$ for $0\le z\le1$, with $K_p$ as in Lemma~\ref{contact}. It is closed because its generating curve lies on the unit slice of the first coordinate and has compact convex hull. With the nonnegative pairing convention,
\[
 (\alpha,\lambda,-1)\in\mathcal C^*
 \quad\Longleftrightarrow\quad
 \alpha+\lambda z\ge K_p(z)\quad(0\le z\le1).
\]
For $\lambda\ge0$ this bounds the expected gain by $\alpha+\lambda x^p$. At equality the law is supported on the zero set of the pairing. The multiplier in Lemma~\ref{cone} fixed the parameter and one time. The exposed face here fixes the possible displacements.

\newpage
\section{Following a contact as the horizon moves}\label{motion}
At any zero in \eqref{eq} define
\[
 g=s/x-b(x,h),\qquad
 R=\left\langle\int_x^r b_h(v,h)\dd v\right\rangle,\qquad
 \Lambda=\frac{\int_x^1 r(r/x)^s\log(r/x)\dd r}{\int_x^1 r(r/x)^s\dd r},
\]
where angle brackets average with density proportional to $rB(r,h)$ on $[x,1]$. Dividing the differential of \eqref{eq} by the common integral of its two terms gives
\begin{equation}\label{move}
 g\dd x=\Lambda\dd s-R\dd h .
\end{equation}
Indeed the integrand vanishes at the lower endpoint, and the log ratio of the two $B$ values is the integral of $b$. Hence $0\le R\le 3J(1-x)/4$ and $\Lambda\ge(1-x)/2$, since $\log(r/x)\ge r-x$ and the weight increases. For the first bound set $r=x+(1-x)t$. The ratio $rB(r,h)/t^2$ decreases on $0<t<1$ since its log derivative times $t$ is $(r-x)(1/r+b)-2<0$. Under density $3t^2$ this ratio has nonpositive covariance with $t$ (pair two independent draws). Hence the weighted mean of $t$ is at most $3/4$.

\begin{lemma}\label{gap}
At contact $g\ge\gamma(1-x)$ and $s\log(1/x)\le\tau$.
\end{lemma}
\begin{proof}
For $z\ge0$ and $0<s<1$,
\[
 (1+z)^s\le1+sz-\frac{s(1-s)z^2}{2(1+z)}.
\]
Integrate $1-(1+t)^{s-1}\ge(1-s)t/(1+t)$, which follows by concavity of the power $1-s$ at 1. Substitute $z=(r-x)/x$ and use $r\le1$. A second-order lower bound on $B(r,h)/B(x,h)$ gives, with $I_j=\int_x^1 r(r-x)^j\dd r$,
\[
 g I_1\ge \tfrac12((1-s)s/x-c)I_2 .
\]
The tangent crosses at a strictly concave point, hence $g>0$. Thus $s/x>b(x,h)\ge l$ and $I_2/I_1\ge2(1-x)/3$ by increasing reweighting. This proves the gap. Finally the mean of $\log(r/x)$ under weight $r$ is at least $\log(1/x)-1/2$. Apply $\exp(z)\ge1+z$ to the power term and use the ratio bound $\exp(M)$ in \eqref{eq}.
\end{proof}

\newpage
\paragraph{The saturation curve.}
At $h=H(x)$ the cap residual is zero, so the two horizons agree precisely when the constant law attains the reduced minimum. Lemma~\ref{contact} gives $p_*(x)=2+s(x)$, and \eqref{move} gives
\[
 s'(x)=\frac{g+RH'}{\Lambda}
 \ge\frac{(\gamma-3JV/4)(1-x)}{\Lambda}>0.
\]
The tilt bound forces $s(0+)=0$. Comparing $\int_x^r b(v,h)\dd v$ with $s\log(r/x)$ bounds $s$ between $x\min_{[x,1]} b$ and $\max_{[x,1]} b$ at $h=H(x)$. Hence $s(1-)=b(1,u)$. This proves the first part of Theorem~\ref{main}.

\begin{cor}\label{inverse}
For $d=p_*^{-1}(2+s)$,
\[
 d=\exp(-A_*/s-1/2)(1+O(s)),\qquad
 A_*=\log\left(2\int_0^1 r\,\frac{B(r,v)}{B(0,v)}\dd r\right)>0
 \quad(s\downarrow0).
\]
\end{cor}
\begin{proof}
Integration of the power term gives
$d^{-s}=d^2+(2+s)\int_d^1 rB(r,H(d))/B(d,H(d))\dd r$.
The integral differs from $\exp(A_*)/2$ by $O(d)$ by smoothness. Thus $s\log(1/d)\to A_*$ and $d$ is exponentially small. Taking logarithms again gives $s\log(1/d)=A_*+\log(1+s/2)+O(d)$, as required.
\end{proof}

\section{What changes at the switch}\label{switch}
Fix $2<p<P$, put $d=p_*^{-1}(p)$, $h_0=H(d)$, and let $a_c(h)$ denote the contact displacement at fixed $p$ near $h_0$. It is smooth by Lemma~\ref{gap}. In particular $a_c(h_0)=d$ and $a_c'=-R/g$ by \eqref{move}. Define $\rho=1-a_c'(h_0)H'(d)$. Then
$1-k\le\rho\le1$.
This estimates how quickly an increase in the budget moves the law beyond the moving contact.

\newpage
\begin{prop}\label{orders}
With $t_+=\max(x-d,0)$ and $q_0=d^p$, the local laws are
\[
\begin{aligned}
 H(x)-h_p(x)&=\frac{-K_p''(q_0)(pd^{p-1}\rho)^2}{2D(d,h_0)}
                       t_+^2+O(t_+^3),\\
 \pi(x,p)&=\frac{pd^{p-1}\rho}{1-d^p}\,t_++O(t_+^2).
\end{aligned}
\]
Here $K_p''$ is evaluated at horizon $h_0$. Both leading coefficients are positive. In particular, the mixed branch leaves the moving contact transversally because $\rho\ge1-k>0$.
\end{prop}
\begin{proof}
With $z_c=a_c(h)^p$, $q=x^p$, the majorant exceeds the graph at $q$ by
\[
 A(h,q)[q-z_c]_+^2,\quad
 A(h,q)=-\int_0^1(1-r)K_p''(z_c+r(q-z_c))\dd r.
\]
This is Taylor's formula on the tangent side and zero on the graph side. Thus $\Psi=f(h,x)-A(h,q)[q-z_c]_+^2$. At contact the derivative in $h$ is $-D(d,h_0)$, so its zero is continuously differentiable with derivative $H'(d)$ there. On the right the tangent equation without the positive part gives a smooth continuation. Consequently $q-z_c(h_p(x))=pd^{p-1}\rho(x-d)+O((x-d)^2)$ on that side. Subtract $f(H(x),x)=0$ and use the mean value formula in $h$. The mass formula follows from $(q-z_c)/(1-z_c)$.
\end{proof}

\paragraph{Why observing the coefficient alone can be ambiguous.}
The quadratic coefficient equals
\[
 C(p)=\frac{h_0^2 B(d,h_0)}{2D(d,h_0)}(s-d b(d,h_0))\rho^2 .
\]
This follows by differentiating $K_p'$ in Lemma~\ref{contact}. As $p\downarrow2$, both $s$ and $d$ tend to zero. As $p\uparrow P$, $d\to1$, $h_0\to u$ and $s\to b(1,u)$. Hence $s-d b(d,h_0)$ tends to zero at both ends. The other factors are bounded, so the positive continuous coefficient tends to zero there. It therefore attains an interior maximum, and every strictly intermediate positive level has at least two preimages. This argument requires no uniqueness assumption about the maximum.

\newpage
\section{Inversion at a fixed budget}\label{massinverse}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
On the mixed branch write $a=a_c(h)$, $h=h_p(x)$ and
\[
 W(x,p,a)=\frac{x^p-a^p}{1-a^p},\qquad
 \bar D=(1-W)D(a,h)+W D(1,h).
\]
Here $\pi=W$. In the horizon equation
$(1-W)f(h,a)+Wf(h,1)=0$
the partial derivative in $a$ vanishes by tangency. With the contact equation normalized as in \eqref{move}, the two rows of the Jacobian in $(h,a)$ are $(-\bar D,0)$ and $(R,g)$. Its determinant $-\bar Dg$ is strictly negative. Write $L_*=f(h,a)-f(h,1)>0$. Then
\[
 \partial_x h=-L_*W_x/\bar D,\qquad
 \partial_p h=-L_*W_p/\bar D,
\]
where the partials of $W$ hold $a$ fixed. Tangency gives $L_*W_x=h^2 B(a,h)x(x/a)^{p-2}$. Put $s=p-2$. At contact, \eqref{eq} implies
\[
 B(a,h)a^{-s}=\frac{(2+s)\int_a^1 rB(r,h)\dd r}{1-a^{2+s}}
 \le K(1+s/2)\frac{1-a^2}{1-a^{2+s}}\le K(1+M/2).
\]
Thus $-V\le\partial_x h<0$. Equation~\eqref{move} at displacement $a$ gives $0\le a_x\le 3JV/(4\gamma)=k$.

At fixed $a$, $W$ is the probability of $r\le x$ under density proportional to $r^{p-1}$ on $[a,1]$. Its $p$ derivative is the strictly negative covariance of that indicator and $\log r$. Also $-W_p\le\E[-\log r]\le1/p$, by truncation from $[0,1]$. Since $L_*\le v^2K/2$, we have $0<\partial_p h\le V$. Consequently
\[
 g\,a_p=\Lambda-R\partial_p h\ge (1-a)(1/2-3JV/4)>0,
\]
because $3JV/4<\gamma<1/3$. As $W_a<0$, the total derivative $\partial_p\pi=W_p+W_a a_p$ is negative.

At fixed $x$, positivity of $g$ forces $a<(p-2)/l$, giving $\pi\to x^2$ as $p\downarrow2$. At the other end $d\le a<x$ by $a_x\ge0$ and continuity at the switch. Hence $a\to x$ and $\pi\to0$ as $p\uparrow p_*(x)$. The deterministic branch has zero mass at 1.

One can also recover the sign of the mass derivative directly from the active feasibility equation. At fixed $x$, differentiate $(1-\pi)f(h,a)+\pi f(h,1)=0$ before eliminating $\pi$. This gives
\[
 L_*\partial_p\pi=-\bar D\,\partial_p h
                  -(1-\pi)h^2aB(a,h)\,\partial_p a<0.
\]
Thus both the delayed horizon and the larger interior displacement reduce endpoint mass.
\end{proof}

\paragraph{An interval inverse.}
Integration gives $d\le a\le d+k(x-d)$. Suppose $z_-\le\pi\le z_+$ with $0<z_-\le z_+<x^2$. Write
\[
 A(x,z,q)=\left(\frac{\max(0,x^q-z)}{1-z}\right)^{1/q}.
\]
This inverts $W$ in its third argument on the positive branch and extends by zero. It is nonincreasing in $z$ and $q$ by the derivative signs above. Therefore
\[
 \max\left(0,\frac{A(x,z_+,P)-kx}{1-k}\right)
 \le d\le A(x,z_-,2).
\]
Applying $p_*$ gives an exponent enclosure, using its limiting value 2 at zero. Even for exact data this conservative enclosure can have positive width. The unique exact solution follows from Theorem~\ref{main}. When zero mass is possible, keep the entire deterministic branch.

\newpage
\begin{cor}\label{stability}
At fixed $0<x<1$ and $2<p_i<p_*(x)$, two positive masses $\pi_i=\pi(x,p_i)$ satisfy
\[
 |p_2-p_1|\le\frac{2P}{1-x^2}|\log(\pi_2/\pi_1)|.
\]
\end{cor}
\begin{proof}
With $j(z)=-z\log z/(1-z)$ one has
$j'(z)=(z-1-\log z)/(1-z)^2\ge1/2$
by integrating $1/t-1\ge1-t$ from $z$ to 1. At fixed contact,
\[
 -W_p=(1-W)[j(x^p)-j(a^p)]/p
 \ge W(1-x^p)/(2p).
\]
The term $W_a a_p$ only increases the magnitude of the negative derivative. Integrate the resulting bound on $-\partial_p\log\pi$.
\end{proof}
This estimate is conservative near the switch. It controls relative mass error and need not remain informative for a fixed absolute noise floor as the mass tends to zero.

\section{Independent endpoint observations}\label{trials}
Suppose each trial at a specified budget gives an independent draw from the optimizing displacement law at the first feasible horizon for the same unknown $2<p<P$. Record only whether the displacement is 1. This assumes access to that law and exact event labels. The number of trials does not include the cost of finding or realizing the first feasible horizon.

Choose exponents $2=p_0<p_1<\cdots<p_m=P$ with $m\ge3$ and let $x_i=p_*^{-1}(p_i)$ for interior indices. At budget $x_j$, $2\le j\le m-1$, no hit is possible when $p\ge p_j$. For $p\le p_{j-1}$ the hit probability is at least
\begin{equation}\label{sampling}
 Q_j=W(x_j,p_{j-1},x_{j-1}+k(x_j-x_{j-1}))>0 .
\end{equation}
Indeed the bound on contact motion applies at $p_{j-1}$ and monotonicity extends it to smaller exponents. For any fixed finite list of interior budgets, all sufficiently large exponents in $(2,P)$ give identically zero observations. This obstruction motivates an interval rather than a point output.

\newpage
\begin{theorem}\label{sample}
Visit stages $j=2,\ldots,m-1$ in order. At stage $j$ use budget $x_j$ for at most
\[
 n_j=\left\lceil\frac{\log\alpha}{\log(1-Q_j)}\right\rceil
\]
trials, where $0<\alpha<1$. On the first hit end the experiment and report $[p_{j-2},p_j]$. If all stages miss, report $[p_{m-2},p_m]$. Coverage is at least $1-\alpha$ for every exponent in $(2,P)$.
\end{theorem}
\begin{proof}
A hit at stage $j$ implies $p<p_j$ almost surely. Thus only the lower endpoint can exclude the truth. Consider the first stage $j$ for which $p_{j-1}>p$, if one exists. Prior reports and a hit at $j$ all have lower endpoints at most $p$. Noncoverage requires reaching $j$ and then missing every trial there. Conditional on reaching it the miss probability is at most $(1-Q_j)^{n_j}\le\alpha$. If no such stage exists, all reports cover almost surely. The critical stage depends on the truth and schedule alone, so no union bound over stages is required.
\end{proof}

\paragraph{Scope of the guarantee.}
The worst reported width is at most $\max_{2\le j\le m}(p_j-p_{j-2})$. The guarantee is a repeated-sampling probability for the complete rule. It is not a posterior probability conditional on a particular stopping stage. A false positive in the zero region can invalidate the upper bound. Even with perfect labels the trial counts can be large. By Corollary~\ref{inverse}, switch budgets are exponentially small near exponent two and a hit has probability at most $x_j^2$.

\paragraph{Fixed-count alternative.}
For $n$ prespecified trials let $y$ be the hit fraction. The interval $|y-\pi|\le\sqrt{\log(2/\alpha)/(2n)}$ has coverage at least $1-\alpha$: the log moment generating function of a centered Bernoulli variable has value and slope zero at the origin and second derivative at most $1/4$ under every exponential tilt. Thus it is bounded by $t^2/8$. Apply Markov's inequality to both tails and optimize in $t$. This interval can be passed to the preceding inverse after intersection with the model range. It is a fixed-size guarantee.

\newpage
\section{Classification errors}\label{errors}
Allow independent trials, including the label noise, with conditional false positive and false negative probabilities bounded by $\epsilon_+$ and $\epsilon_-$ given the true binary state. Rates may vary between trials. Use the same grid and report intervals as in Theorem~\ref{sample}. Replace a hit by at least $t_j$ observed positives in a block of $N_j$ trials. One can stop within the block upon the $t_j$th positive.

\begin{prop}\label{noise}
Write $U_j=(1-\epsilon_-)Q_j$ and assume $U_j>\epsilon_+$. For $B(n,q)$ binomial, choose integers $1\le t_j\le N_j$ such that
\[
 \Pr[B(N_j,\epsilon_+)\ge t_j]\le\delta_j,\qquad
 \Pr[B(N_j,U_j)<t_j]\le\beta .
\]
Then coverage is at least $1-\sum_j\delta_j-\beta$.
\end{prop}
\begin{proof}
For $p\ge p_j$ every observed positive has probability at most $\epsilon_+$. For $p\le p_{j-1}$ each trial is positive with probability at least $U_j$. Comparing each indicator to the corresponding constant-rate indicator using a shared uniform draw per trial gives both binomial bounds, also conditional on reaching the block.

A reported upper endpoint below $p$ requires a positive decision at some stage with $p>p_j$. Its probability is bounded by the sum of the $\delta_j$. For the lower endpoint consider the first index $j$ with $p_{j-1}>p$. If none exists the lower endpoint is safe. Otherwise a lower endpoint above $p$ requires reaching this stage and failing its test, with probability at most $\beta$. This accounts for all errors, including the terminal report.
\end{proof}

\paragraph{What the separation means.}
The two binomial tails correspond to the two operating points in the sampling plan of~\cite{nist}, with acceptance number $t_j-1$. Here we impose inequalities and use independent labels with bounded error rates. The role of the dual analysis is to supply the alternative probability at a neighboring exponent. If $U_j\le\epsilon_+$, the two probability ranges inferred from these bounds overlap. In the relaxed binary model a common rate then makes the sum of the two errors at least one for any test. This does not rule out sharper bounds from the original model.

\newpage
\section{A polynomial example}\label{example}
Take $I=[0,2]$ and consider
\[
 F(t,\mu)=270-200\mu+\mu t-t^2/2+t^3/60,
 \qquad G(t,\mu)=\mu-t+t^2/20 .
\]
On $[0,2]\times I$ use $L=2$, $m=.8$, $K=B_0=1$, $A=198$ and the conservative lower bound $D_0\ge156$. The root is $Y(h)=h-h^2/20$. The functions $f(h,1)$ and $f(h,0)$ are positive at $h=1$ and negative at $h=2$, and decrease strictly between them. Since $f(h,1)<f(h,0)$, their zeros satisfy $1<u<v<2$.

The kernel is affine in displacement:
\[
 B(a,h)=1-h/10+ha/20,\quad
 b(a,h)=\frac{h}{20-2h+ha},\quad b_h=\frac{20}{(20-2h+ha)^2}.
\]
Thus $ab$ increases strictly and we may use $l=.05$, $M=.125$, $c=0$, $J=.08$. These give $\tau<.206$, $V<.028$ and $k<.113$. The tests are strict, so small smooth perturbations preserving the sign conditions also satisfy the required inequalities with suitable slack.

For $0<x<1$ solve $f(h,x)=0$ and then
\[
 \frac{x^{-s}-x^2}{2+s}-\frac{1-x^2}{2}
 =b(x,h)\frac{(1-x)^2(2+x)}6.
\]
This is \eqref{eq} with its linear ratio integrated exactly. For illustration we specify the grid by $x_j=j/5$, $j=1,\ldots,4$, so the corresponding exponent thresholds are outputs. The end values in the last column are one-sided limits.
\begin{center}
\begin{tabular}{rcc}
$x$ & $H(x)$ & $2+s(x)$\\ \hline
0 &1.461640134&2\\
.2&1.461422529&2.034195014\\
.4&1.460760668&2.047212800\\
.6&1.459642267&2.058436756\\
.8&1.458056916&2.068767018\\
1&1.455996255&2.078515744
\end{tabular}
\end{center}

\newpage
\begin{center}
\includegraphics[width=.93\linewidth]{example.pdf}
\end{center}
\noindent\textbf{Figure 1.} The left panel shows the interior threshold and its limiting values. The four marked interior budgets determine the grid. The right panel shows the intervals reported by the three-stage design and its final no-hit outcome.

\paragraph{A 95 percent design.}
Using $.113$ in place of $k$ in \eqref{sampling} gives three successive probability lower bounds exceeding $.1133294$, $.2171900$ and $.4088001$. The corresponding trial caps are 25, 13 and 6. The following endpoints are rounded outwards.
\begin{center}
\begin{tabular}{lrrr}
First hit budget & Trial cap & Lower endpoint & Upper endpoint\\ \hline
.4 &25&2&2.047213\\
.6 &13&2.034195&2.058437\\
.8 &6&2.047212&2.068768\\
No hit & &2.058436&2.078516
\end{tabular}
\end{center}
Thus 44 draws suffice in the worst case for these intervals. This example certifies a particular design, with no minimality claim. The included script brackets the horizon and exponent by opposite signs at each of 99 interior grid points. The limiting values are evaluated separately. For each stage it checks both $(1-Q_j)^{n_j}<.05$ and $(1-Q_j)^{n_j-1}>.05$ using the conservative contact bound. The signs, grid intervals and stopping table agree at 192 and 256 bits.

\paragraph{An interior observation.}
At $x=.6$ and $p=2.04$ the two enclosures are
\[
 .284705900274<a<.284705900277,\qquad
 .298655767963<\pi<.298655767966.
\] To check these values, bracket the contact in $(.2,.4)$ by the two signs in \eqref{eq} at each trial horizon. The weighted residual changes sign between $1.459636187975$ and $1.459636187978$. The contact is nonincreasing in the horizon by \eqref{move}. Thus the endpoint contacts of the refined horizon bracket enclose the displacement used to compute the mass.

\newpage
\paragraph{A noisy 95 percent design.}
For illustration take $\epsilon_+=.01$ and $\epsilon_-=.05$. Set $\delta_j=.01$ and $\beta=.02$. Using the same intervals as before, the first block with at least $t_j$ positives selects the report. If none qualifies, use the no-hit interval. The two right columns are rounded upper bounds on the binomial tails.
\begin{center}
\begin{tabular}{rrrrr}
Budget & Block size & $t_j$ & False alarm & Miss\\ \hline
.4 &82&4&.009428&.018853\\
.6 &34&3&.004747&.018483\\
.8 &13&2&.007249&.015517
\end{tabular}
\end{center}
Thus 129 trials suffice. The computation uses exact rational arithmetic with downward rounded $Q_j$ from the schedule. For increasing block sizes it tests the smallest count threshold meeting the false alarm constraint, which minimizes the miss probability at that size. The rates are illustrative bounds, not estimates from observations.

\paragraph{A comparison of sufficient conditions.}
Replacing the weighted mean by its upper endpoint and using only $s\log(1/a)\le\tau$ would give
\[
 k_{\rm crude}=\frac{J v^2 K e^\tau}{D_0\gamma},\qquad
 \frac{k}{k_{\rm crude}}=\frac{3(1+M/2)}{4e^\tau}<\frac34
\]
for $J>0$. To compare certificates on a common rectangle, replace $270-200\mu$ by $48.6-36\mu$ in the cubic. The two endpoint functions still have opposite signs at 1 and 2. Now $A=34$ and $D_0=25.2$. With the same conservative upper bound 2 on $v$ and the same shape constants, the crude test gives a number above $1.05$ while the refined test gives a number below $.695$. This comparison fixes the input bounds. A tighter rectangle might pass both tests.

\newpage
\section{Observations near the first horizon}\label{approx}
Fix $0<x<y<1$ and $2<p<P$. Write $h_*=h_p(x)$, $q=x^p$ and take a feasible pair at $h_*\le h\le v$ with $h-h_*\le\delta$. Normalize by the actual horizon, $Z=|S-T|/h$. The exact endpoint event is fragile. In a mixed optimizer replace displacement 1 by $1-t$ and retain the weights. The cost decreases and the residual at $h_*$ is $O(t)$. Increasing the horizon by this residual divided by $D_0$ restores feasibility via the reduced construction, yet the endpoint probability is zero. We therefore count $Z\ge y$.

\begin{theorem}\label{robust}
At $h_*$ let $a$ be the smaller optimal displacement, taking $a=x$ in the deterministic case. Write $r=a^p$ and let $\ell$ be the tangent to $K_p$ at $r$, of slope $\nu>0$. Define
\[
 \Delta(z)=\ell(z^p)-K_p(z^p),\qquad
 E=\delta\max_{[0,1]\times[u,v]}D .
\]
There exists $C>0$ such that
\begin{equation}\label{margin}
 \Delta(z)\ge C(z^2-a^2)^2\min(1-a,1-z),\qquad 0\le z\le1 .
\end{equation}
For any such $C$,
\begin{equation}\label{transfer}
 |\Pr(Z\ge y)-\pi(x,p)|
 \le\frac{1}{1-x^2}\left[
 \frac{E}{\nu}+\frac P2\sqrt{\frac{E}{C(1-y)}}
 +\frac{PE}{C(y^2-x^2)^2}\right].
\end{equation}
\end{theorem}
\begin{proof}
The tangent is a majorant by Lemma~\ref{contact}. Away from $a$ and 1 the gap is positive. At $a$ the contact is strictly concave in cost, so the gap has positive second derivative in displacement. At 1 it is either positive or has negative derivative by strict convexity on the final arc and the strictly larger final slope ($K_p'(1)>\nu$). Compactness after taking these limits gives \eqref{margin}.

The two dual bounds combine directly. Lemma~\ref{cone} gives $\E f(h,Z)\le0$. At $h_*$ we have $\ell(q)=f(h_*,0)$. Hence
\[
 0\le\E\Delta(Z)+\nu(q-\E Z^p)=\E f(h_*,Z)\le E .
\]
Both terms on the left are nonnegative. This identity also permits $\E f(h,Z)\le e$ for $e\ge0$ by replacing $E$ with $E+e$, provided the moment constraint is retained.
\newpage
Put $I_y=\mathbf 1_{\{Z\ge y\}}$. Below $y$ the difference $|Z^p-r|$ is at most $(P/2)|Z^2-a^2|$. Above or at $y$ the difference $1-Z^p$ is at most $P(1-Z)$. Apply Cauchy--Schwarz below $y$ and the linear part of \eqref{margin} above it to obtain
\[
 \E|Z^p-r-(1-r)I_y|
 \le (P/2)\sqrt{E/[C(1-y)]}+PE/[C(y^2-x^2)^2].
\]
Since $q=r+(1-r)\pi$ and $1-r\ge1-x^2$, adding the budget slack proves \eqref{transfer}.
\end{proof}

\begin{prop}[Sharpness on the mixed branch]\label{sharp}
At any fixed mixed point the order $\sqrt\delta$ in \eqref{transfer} cannot be replaced by $o(\sqrt\delta)$ over all feasible laws.
\end{prop}
\begin{proof}
Use displacements $a+t$ and 1 with weight $w(t)=W(x,p,a+t)$ at 1. For small positive $t$ this keeps the cost exactly $q$. At $h_*$ the residual is $(1-w(t))\Delta(a+t)$, positive and of order $t^2$. Increasing the horizon by the residual divided by $D_0$ suffices, keeping normalized displacements fixed and choosing $\mu=Y(h)$ and $T=h$. This is possible since $h_*<v$. The counted mass changes by $W_a t+O(t^2)$ with $W_a<0$. Taking $\delta$ equal to this horizon increase proves the claim.
\end{proof}

\paragraph{From probability to exponent.}
For an error bound $b$ uniform in the candidate exponents, enlarge any confidence interval for the window probability by $b$ at both ends before using Section~\ref{massinverse}. If $[\ell_0,u_0]$ is the enlarged interval with $\ell_0>0$, the compatible exponent set has diameter at most $2P\log(u_0/\ell_0)/(1-x^2)$ by Corollary~\ref{stability}. If zero is included, deterministic exponents cannot be discarded using this enclosure alone. The general compactness argument gives only a pointwise constant. The next theorem gives an explicit uniform constant for the full class.

\newpage
\begin{theorem}[Uniform support gap]\label{uniform}
Under the hypotheses of Theorem~\ref{main}, simultaneously for $0<x<1$ and $2<p<P$, \eqref{margin} holds with
\[
 C=\frac{u^2 m\gamma}{8},\qquad \nu\ge u^2m/P .
\]
More precisely, at $h_*$ let $m_B=\min B$, $d_B=\min B_a$, with both minima over displacement. One may use
\[
 C=\frac{h_*^2}{24}\big[(1-M)d_B-c m_B\big].
\]
\end{theorem}
\begin{proof}
Suppress $h_*$ and set $s=p-2$, $\eta=(1-M)/2$. For the contact displacement $a$ define the divided differences
\[
 U(z)=B(a)a^{-s}\frac{z^s-a^s}{z-a},\qquad
 W_B(z)=\frac{B(z)-B(a)}{z-a},\qquad T=U-W_B .
\]
Extend continuously at $a$. Then $\Delta'(z)=h_*^2z(z-a)T(z)$.
We have $W_B\ge d_B$ and $W_B'\ge-c m_B/2$ by integrating $tB_{aa}(a+t(z-a))$ over $0\le t\le1$. The positive function $U$ is decreasing and convex by the integral formula for the divided difference of $z^s$.

For $z>a$, Jensen's inequality applied to $t^{s-1}$ gives
\[
 \frac{s z^{s-1}(z-a)}{z^s-a^s}
 \le\left(\frac{z+a}{2z}\right)^{1-s}
 \le1-\frac{(1-s)(z-a)}{2z}.
\]
Consequently $-(\log U)'\ge\eta/z$. For $a\le t\le r\le1$,
\[
 U(t)-U(r)\ge[1-(t/r)^\eta]U(t)\ge\eta(r-t)U(t).
\]
The last inequality follows by concavity and $r\le1$.

Give $[a,1]$ weight $w(r)=r(r-a)$. Bars denote weighted means. Since $\Delta(1)\ge0$, we have $\overline T\ge0$ and $\overline U\ge d_B$. Split at $a<z<1$, using subscripts $L,R$ for the two conditional means and $\theta$ for the right weight fraction. Thus $U_L\ge\overline U\ge d_B$.

\newpage
For independent left and right locations $t,r$ with means $\mu_L,\mu_R$, the covariance of $t$ and $U(t)$ is nonpositive. Averaging the divided difference bounds gives
\[
 T_L-T_R\ge(\eta U_L-cm_B/2)(\mu_R-\mu_L)
 \ge \tfrac12 A_B(\mu_R-\mu_L),\quad
 A_B=(1-M)d_B-cm_B\ge3m_B\gamma>0 .
\]
Write $\mu(z)$ for the weighted mean location on $[a,z]$. Direct integration with $b=z-a$ gives
\[
 \mu(z)=a+b\frac{a/3+b/4}{a/2+b/3}.
\]
The ratio increases from $2/3$, hence $\mu'(z)\ge2/3$. It follows that
\[
 T_L=\overline T+\theta(T_L-T_R)
 \ge \tfrac12 A_B[\mu(1)-\mu(z)]\ge A_B(1-z)/3 .
\]
Since $r-a\ge(r^2-a^2)/2$, the left weight is at least $(z^2-a^2)^2/8$. Multiplying by $h_*^2 T_L$ gives \eqref{margin} above $a$.

As $z\downarrow a$, $T(a)\ge A_B(1-a)/3$ and $U(a)\ge d_B$. Below $a$, convexity gives $U'(z)\le U'(a)\le-\eta U(a)$, so $T'(z)\le-A_B/2$ for $0<z<a$. Thus $T(z)\ge T(a)$. Integrate backwards using $a-r\ge(a^2-r^2)/2$ to get the other half of \eqref{margin}. Finally $\nu=h_*^2B(a)a^{-s}/p$ proves the slope bound.
\end{proof}

\paragraph{Scope of uniformity.}
With these constants \eqref{transfer} is uniform in the exponent for fixed $x,y$. It also holds uniformly over budgets bounded away from the window threshold when $y<1$ is fixed. Its displayed denominators deteriorate when $x$ approaches $y$ or $y$ approaches one. The square-root order concerns the probability, while inverting a positive mass additionally involves the logarithmic error in Corollary~\ref{stability}.

\newpage
\subsection*{Certifying the horizon tolerance}
A lower bound on the unknown first horizon can itself be obtained from the moment dual cone. For a trial horizon $h_-\in[u,v]$, certify an affine majorant $\alpha+\lambda z$ of its gain curve at exponent $p_0$, with $\lambda\ge0$. If
\[
 f(h_-,0)-\alpha-\lambda x^{p_0}>0 ,
\]
then $h_-<h_{p_0}(x)\le h_p(x)$ for every $p\ge p_0$. Indeed the first inequality follows from Lemma~\ref{cone}, and the second follows by nesting of moment constraints. Thus a feasible trial with $h\le h_-+\delta$ has the required tolerance for this candidate range. This test can be conservative for a broad range. It requires a feasibility guarantee for the actual trial.

\paragraph{A nonaffine example.}
Add $t^4/12000$ to the cubic $F$ of Section~\ref{example}. Then $Y(h)=h-h^2/20-h^3/3000$ and
\[
 B(a,h)=1-h/10-h^2/1000+(h/20+h^2/1000)a-h^2a^2/3000 .
\]
The endpoint signs at 1 and 2 persist, with $Y$ interior. Retain $A,B_0,L,K$ and take $m=.796$. On $1\le h\le2$,
\[
 .796\le B\le1,\quad .05\le B_a\le.104,\quad
 -.104\le B_h<0,\quad 0<B_{ah}\le.054.
\]
Thus we may use $l=.05$, $M=.131$, $c=.0034$, $J=.09$. Indeed $-B_{aa}\le8/3000$, $(ab)_a\ge l-c-M^2>0$, and $b_h=B_{ah}/B-B_a B_h/B^2$. These bounds give $k<.14$ and $u^2m\gamma/8>.00132$ even though the kernel is strictly concave in displacement.

For $x=.6$, $p_0=p=2.04$ the certified brackets are
\[
\begin{aligned}
 1.46085479090855&<h_*<1.46085479090858,\\
 .27210297977188&<a<.27210297977193,\\
 .30378611796022&<\pi<.30378611796026 .
\end{aligned}
\]
At each outer endpoint, opposite signs of $J_p(a^p)$ bracket the contact in $(.1,.5)$. The tangent value gives a positive reduced residual at the lower horizon and a negative one at the upper horizon. Equation~\eqref{move} orders the contacts. For $y=.9$ and $\delta=10^{-12}$ the probability error in \eqref{transfer} is below $.002056$ using $\max D\le202$.
\newpage
\subsection*{A window design with a horizon tolerance}
For the original cubic use $h_*>1$, $P<2.125$, $s<.125$ and $B\ge.8$. Since $B_a=h_*/20\ge.05$ and $c=0$, Theorem~\ref{uniform} gives
\[
 C=.05(1-.125)/24,\quad \nu\ge .8/2.125,\quad E=202\delta
\]
where the last expression is an upper bound since $|G|\le2$, $|F_\mu|\le200$ and $0<Y'\le1$. Suppose each independent trial is feasible with horizon excess at most $10^{-12}$ and records $Z\ge.9$ without further classification error. These are assumptions on the experiment. The number of trials excludes the cost of certifying feasibility and horizon accuracy.

Let $b_j$ denote an upward rounding of \eqref{transfer}. The success probability is at most $b_j$ for $p\ge p_j$ and at least $Q_j-b_j$ for $p\le p_{j-1}$. Apply the proof of Proposition~\ref{noise} with these two probabilities in the binomial tails, keeping $\delta_j=.01$, $\beta=.02$. Use the same exponent intervals as in Section~\ref{example}.
\begin{center}
\begin{tabular}{rrrrrr}
$x_j$ & $b_j$ & $N_j$ & $t_j$ & False alarm & Miss\\ \hline
.4 & .0013321666 &50&2&.002084&.019249\\
.6 & .0017494147 &25&2&.000894&.018254\\
.8 & .0031294735 &12&2&.000634&.017852
\end{tabular}
\end{center}
The two tail columns are rounded up. The rule uses at most 87 trials with at least 95 percent coverage. This and the 129-trial design address different errors. To allow both errors together, valid null and alternative bounds are $\epsilon_++(1-\epsilon_+)b_j$ and $(1-\epsilon_-)(Q_j-b_j)$, respectively. With independent trials and conditional error caps $.01$ and $.05$ for the window label, the recalculated $(N_j,t_j)$ pairs are $(97,5)$, $(34,3)$ and $(17,3)$. Their respective false alarm bounds are $.005065$, $.007366$, $.001332$ and their miss bounds are $.018674$, $.019491$, $.016597$. Thus 148 trials suffice under both errors.

\newpage
\section{What a horizon observation identifies}\label{identify}
Fix $0<x<1$ and abbreviate $p_c=p_*(x)$, $H=H(x)$ and $h(p)=h_p(x)$. For $h(2)<t<H$ define $R_x(t)$ by
\[
 \Psi(t,x,R_x(t))=0,\qquad 2<R_x(t)<p_c .
\]
We distinguish an observed feasible horizon from a certified bracket for the first feasible horizon. All statements in this section concern deterministic information, with no sampling assumptions.

\begin{theorem}[Identified sets from horizons]\label{identified}
The inverse $R_x$ exists and is strictly increasing. For $2<p<P$:
\begin{enumerate}
\item Feasibility at $t\in(h(2),H)$ alone identifies exactly $(2,R_x(t)]$. Even knowledge of the full feasible law and control cannot exclude any lower exponent than the truth on the basis of feasibility alone.
\item Suppose an independent guarantee gives infeasibility at $t_-$ and feasibility at $t_+$, where $h(2)<t_-<t_+<H$. The exact set consistent with these two statements is
\[
 (R_x(t_-),R_x(t_+)] .
\]
The upper trial then has horizon excess at most $t_+-t_-$.
\item Given only feasibility at $t$ and a prior lower endpoint $p_L$ with $2\le p_L<R_x(t)$, the least uniform upper bound on the excess is $t-h(p_L)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Section~\ref{massinverse} gives $h'(p)>0$ on $(2,p_c)$, and $h$ equals $H$ thereafter. As $p\downarrow2$ the contact tends to zero and the mass tends to $x^2$. Passing to any subsequential limit of the horizon equation gives the unique endpoint-chord root $h(2)$. Continuity at $p_c$ follows from convergence of the contact to $x$. The signs of $\Psi$ now give the two identified sets. For a given feasible law, monotonicity of probability-space power means preserves feasibility at every smaller exponent. The last bound follows by monotonicity and is attained or approached by taking exponents at or arbitrarily close to $p_L$.
\end{proof}

\newpage
\paragraph{How to certify the direction of each test.}
For the lower end, exhibiting a feasible law at $t_-$ for a candidate $p_0$ excludes $p\le p_0$ if the actual problem is known to be infeasible there. For the upper end, a dual majorant proving infeasibility at $t_+$ for $p_1$ excludes $p\ge p_1$ given actual feasibility. A failed search for a feasible law does not certify actual infeasibility. When only the upper observation is available, a dual certificate at a prior lower endpoint bounds the excess as in Section~\ref{approx}. It cannot manufacture a lower endpoint for the exponent.

If $t_+\ge H$, the upper observation excludes no exponent. If $t_-\le h(2)$, the lower statement excludes none in $(2,P)$. With an independent guarantee $0\le t-h(p)\le\delta$ one instead inverts the closed bracket $[t-\delta,t]$, retaining equality at its lower end. For a trial at $t_+$ in Theorem~\ref{identified}, use $\delta=t_+-t_-$ in \eqref{transfer}. The intersection of the deterministic set with any valid window confidence set preserves its coverage when the bracket is guaranteed. A random bracket with its own failure probability requires accounting for that additional error.

\begin{prop}[Inverse sensitivity]\label{sensitivity}
Put $D_{\max}=\max D$ over the rectangle of Theorem~\ref{robust} and define
\[
 L_x=\frac{4M}{x(1-x)},\qquad
 A_x=\frac{u^2m(1-x^2)^2(1-k)x^{P-1}}{4P D_{\max}L_x}.
\]
For $h(2)<t_-<t_+<H$ the width $w=R_x(t_+)-R_x(t_-)$ satisfies
\[
 w\le\sqrt{2(t_+-t_-)/A_x}.
\]
If $R_x(t_+)\le p_c-\epsilon$ with $\epsilon>0$, then $w\le(t_+-t_-)/(A_x\epsilon)$.
\end{prop}
\begin{proof}
Set $d=p_*^{-1}(p)$ for $2<p<p_c$. For $d\ge x/2$, Section~\ref{motion} gives $p_*'(d)\le g/\Lambda\le 2M/[d(1-d)]\le L_x$. Hence $p_c-p\le L_x(x-d)$, also true for $d<x/2$ since $p_c-p\le M$. The contact bound in Section~\ref{massinverse} gives
\[
 \pi\ge x^p-a^p\ge x^{P-1}(x-a)
 \ge x^{P-1}(1-k)(p_c-p)/L_x .
\]
\newpage
By integration of the loss derivative, $L_*\ge u^2m(1-x^2)/2$. The estimate for $-W_p$ in Corollary~\ref{stability} now gives
\[
 h'(p)=L_*(-W_p)/\bar D\ge A_x(p_c-p).
\]
Integration between the two inverse endpoints yields $t_+-t_-\ge A_x[w(p_c-R_x(t_+))+w^2/2]$, proving both bounds.
\end{proof}

\paragraph{Sharpness at saturation.}
Let $C_c$ denote the positive quadratic coefficient in Proposition~\ref{orders} evaluated at $p_c$. The smooth continuation in that proof holds jointly near $(x,p_c)$ by the implicit function theorem: the contact derivative is nonzero and the horizon derivative of the residual is $-D$ at the switch. Thus as $p\uparrow p_c$,
\[
 H-h(p)=\frac{C_c}{p_*'(x)^2}(p_c-p)^2+O((p_c-p)^3).
\]
It follows that $p_c-R_x(H-e)=p_*'(x)\sqrt{e/C_c}+O(e)$ as $e\downarrow0$. In particular the interval between $H-2e$ and $H-e$ has inverse width asymptotic to $(\sqrt2-1)p_*'(x)\sqrt{e/C_c}$. This loss of precision occurs even with exact horizon information up to the bracket width. It is distinct from perturbing a displacement law in Proposition~11.

\paragraph{Synthetic brackets for the quartic.}
For $x=.6$ we have $h(2)\approx1.46081659$ and $H\approx1.46086149$. Use $t_-=t_+-e$ with the respective upper horizons
\[
 t_+=1.46085479090858,\qquad t_+=1.4608614920356502402-e .
\]
Entries are rounded upper bounds.
\begin{center}
\begin{tabular}{rcc}
$e$ & Interior width & Near-saturation width\\ \hline
$10^{-8}$ & $1.514\cdot10^{-5}$ & $3.026\cdot10^{-4}$\\
$10^{-10}$ & $1.515\cdot10^{-7}$ & $3.022\cdot10^{-5}$\\
$10^{-12}$ & $1.515\cdot10^{-9}$ & $3.022\cdot10^{-6}$
\end{tabular}
\end{center}
Each inverse is bracketed at a fixed horizon. The contact test first decides whether the constant law suffices. Otherwise a tangent to the endpoint determines both the primal weights and the dual bound. The script checks the residual signs again at the outward rounded exponent endpoints.

\newpage
\paragraph{Why the lower observation matters numerically.}
For the interior bracket of width $10^{-12}$, outward rounding gives
\[
 2.0399999985027 < p < 2.0400000000173 .
\]
With only the same feasible upper horizon, the exponent may approach 2. The worst excess then exceeds $3.81\cdot10^{-5}$, far above the tolerance used in the window design. In this example the signs at $p=2.04$ validate a synthetic bracket. They are not an observation of infeasibility for an unknown exponent. All reported widths are conditional on the corresponding two horizon statements.
\section{Combining a random horizon bracket with window data}\label{joint}
Fix $0<x<y<1$ and keep the notation of Section~\ref{identify}. Only the truncated exponent $p^\circ=\min(p,p_c)$ can be distinguished over the entire range by ideal mass and first horizon at this budget. The following estimate complements the logarithmic bound of Corollary~\ref{stability}.

\begin{lemma}[Absolute mass error]\label{absolute}
Set $b_0=1/2-3JV/4>0$ and
\[
 \sigma_x=(1-x^2)\min\left\{\frac{3x^P}{8P},
 \frac{x(1-x)b_0}{M}(x/2)^{P-1}\right\}.
\]
Then $|p_1^\circ-p_2^\circ|\le|\pi(x,p_1)-\pi(x,p_2)|/\sigma_x$.
\end{lemma}
\begin{proof}
On the mixed branch $-\partial_p\pi=-W_p-W_a a_p$. Both terms are positive. For $a\le x/2$ one has $W\ge3x^P/4$. Use $-W_p\ge W(1-x^2)/(2P)$ from Corollary~\ref{stability}. For $a>x/2$ we have $g\le 2M/x$, so Section~\ref{massinverse} gives $a_p\ge x(1-x)b_0/(2M)$. Also
\[
 -W_a=\frac{p a^{p-1}(1-x^p)}{(1-a^p)^2}
 \ge 2(x/2)^{P-1}(1-x^2).
\]
Integration up to the continuous limit at $p_c$ proves the claim since the mass is zero thereafter.
\end{proof}

\paragraph{Information supplied by the experiment.}
Let $I$ be a random closed interval. With probability at least $1-\alpha_h$, both $h(p)\in I$ and the following design guarantee hold: the window data come from feasible laws at horizons in $[h(p),h(p)+\delta]\cap[u,v]$. Here $\delta$ is a supplied tolerance. It can be the width of $I$ if all those trials are feasible at horizons in $I$. A smaller tolerance needs separate justification within the same error budget. Write $\bar q$ for the average true window probability of the trial laws. Suppose a second interval $J$ covers $\bar q$ with probability at least $1-\alpha_w$. Both guarantees are required at every admissible exponent.

\newpage
\begin{theorem}[Joint confidence set]\label{jointset}
Let $B(\delta)$ be the right side of \eqref{transfer} using $E=\delta D_{\max}$, $C=u^2m\gamma/8$ and $\nu=u^2m/P$, or any valid uniform upper bound. Report
\[
 \mathcal S=\{2<p<P:h(p)\in I,\quad
             \operatorname{dist}(\pi(x,p),J)\le B(\delta)\}.
\]
Coverage is at least $1-\alpha_h-\alpha_w$, without independence between the two guarantees. With $e=|I|$ and $r=|J|/2$ denoting lengths and half lengths, respectively, the nonempty set satisfies
\[
 \operatorname{diam}\{p^\circ:p\in\mathcal S\}
 \le \min\left\{\sqrt{2e/A_x},\,2(r+B(\delta))/\sigma_x\right\}.
\]
If $\sup I<H$ or $\inf J>B(\delta)$, the same bound holds for the original exponent. If all candidates lie below $p_c-\epsilon$, the first entry can be replaced by $e/(A_x\epsilon)$.
\end{theorem}
\begin{proof}
On the first event, average Theorems~\ref{robust} and~\ref{uniform} over the trial laws to obtain $|\bar q-\pi(x,p)|\le B(\delta)$. On the intersection of the two events the truth belongs to the set. A union bound controls the complement. Both constraints are inverse images of intervals under monotone functions. Any two candidates have horizon difference at most $e$ and mass difference at most $2r+2B(\delta)$. Apply Proposition~\ref{sensitivity} to their truncated exponents, extending by continuity to $p_c$, and Lemma~\ref{absolute}. Either stated exclusion test removes the plateau.
\end{proof}

\paragraph{Constructing the second interval.}
For a fixed block of $n$ independent exact window labels take $J$ centered at the observed fraction with radius $\sqrt{\log(2/\alpha_w)/(2n)}$, clipped to $[0,1]$. The argument in Section~\ref{trials} applies separately to each centered indicator, allowing unequal probabilities. The same construction works for fresh conditionally independent labels after a pilot fixes the design, with conditional probabilities in $\bar q$. Reusing selected data requires a valid coverage argument of its own. An empty intersection is reported as such and counts as a coverage failure.

\newpage
\begin{prop}[Indistinguishability at a common horizon]\label{common}
Take a closed bracket $I=[t_-,t_+]$ strictly inside $(h(2),H)$ of width $e$, and allow $\delta=e$. There is a single law at $t_+$ compatible with every $p$ in $[R_x(t_-),R_x(t_+)]$. In the model supplying only this bracket and draws at $t_+$, any confidence set with uniform coverage $1-\alpha$ has diameter at least $R_x(t_+)-R_x(t_-)$ with probability at least $1-2\alpha$ under this common law.
\end{prop}
\begin{proof}
Use the optimizer for $R_x(t_+)$ at $t_+$. Its moment constraint remains valid at every smaller exponent and the sign constraints do not change. In the indicated interval the horizon excess is at most $e$. Even the full joint observations then have the same distribution at both endpoint exponents for any fixed number of independent draws. Under that distribution each endpoint is covered with probability at least $1-\alpha$. Both are covered with probability at least $1-2\alpha$.
\end{proof}
For $I=[H-2e,H-e]$, Section~\ref{identify} gives a lower bound of order $\sqrt e$. Thus the two square-root estimates do not force a fourth-root rate. For fixed $x,y$ and $\delta=e$ the horizon bound already gives the sharp worst-case order on this family. At the plateau a common deterministic optimizer at $H$ is compatible with every $p\ge p_c$ in the model. No contraction of the entire plateau follows from these observations.

\paragraph{Two distinct information regimes.}
Window information can improve a particular interval. The proposition rules out a guaranteed improvement in the worst case when a common upper-horizon law is allowed. In the next illustration, a pilot gives a coarse interval for the first horizon. A separate specification limits the excess of the laws generating the labels. Only the pilot interval and labels are used in the calculation. If accurate trial times are also available, the horizon constraint can be tightened directly.

\newpage
\subsection*{A synthetic calculation with the quartic}
At $x=.6$, $y=.9$, suppose the first guarantee has failure probability at most $.01$ and gives
\[
 I=[1.460850,1.46085545],\qquad \delta=10^{-12}.
\]
The small tolerance is an explicit additional assumption on the sampling process. With $\alpha_w=.04$, take a hypothetical count of 3040 positives in 10000 fresh independent trials. The radius is below $.013986$, and Section~\ref{approx} gives $B(\delta)<.002056$. An outward interval for the ideal mass is therefore $[.287958,.320042]$. This is a worked output of a procedure with at least 95 percent coverage under the stated assumptions, not a conditional probability for this particular count.

\begin{center}
\begin{tabular}{rcccc}
$p$ & $\Psi(t_-)$ & $\Psi(t_+)$ & $\pi-.320042$ & $\pi-.287958$\\ \hline
2.0330 & $-$ & $-$ & $+$ & $+$\\
2.0366 & $+$ & $-$ & $+$ & $+$\\
2.0400 & $+$ & $-$ & $-$ & $+$\\
2.0411 & $+$ & $+$ & $-$ & $+$\\
2.0424 & $+$ & $+$ & $-$ & $-$
\end{tabular}
\end{center}
Here $\Psi(t)$ abbreviates $\Psi(t,x,p)$ and $t_\pm$ are the ends of $I$. Each mass is computed at its own first horizon by enclosing the zero of the reduced residual and then the contact. Monotonicity and the signs give the following outer intervals.
\begin{center}
\begin{tabular}{lcc}
Constraint & Exponent enclosure & Width\\ \hline
Horizon & $[2.0330,2.0411]$ & .0081\\
Window & $[2.0366,2.0424]$ & .0058\\
Intersection & $[2.0366,2.0411]$ & .0045
\end{tabular}
\end{center}
If only $\delta=|I|$ is supplied, the same transfer bound before clipping exceeds one. This window calculation then excludes no candidate. The comparison isolates the role of the additional tolerance.

\newpage
\section{Several budgets and the spacing of thresholds}\label{spacing}
From here on, $h_b(p)$ denotes the first horizon at budget $b$ and exponent $p$ (previously written $h_p(b)$). Put $c_b=p_*(b)$. Each budget has its own feasible law and control, with a common exponent. The information consists of closed first-horizon brackets $I_b$ and, optionally, observations at their upper endpoints. The bracket widths and allowed horizon excesses are both $e>0$ unless stated otherwise.

\begin{theorem}[Finite designs]\label{finite}
For a nonempty finite set $\mathcal B\subset(0,1)$ the exact set identified by the brackets alone is
\[
 S=\bigcap_{b\in\mathcal B}\{p\in(2,P):h_b(p)\in I_b\}.
\]
For any $p_1<p_2$ in $S$, a common collection of upper-endpoint laws exists for all $p\in[p_1,p_2]$ if the upper endpoints are admissible horizons in $[u,v]$. If $p_2\le c_b$ for some $b$, then $w=p_2-p_1$ satisfies
\[
 A_b[(c_b-p_2)w+w^2/2]\le e ,
\]
where $A_b$ is from Proposition~\ref{sensitivity} at $x=b$.
\end{theorem}
\begin{proof}
Membership in the intersection is necessary and sufficient because the horizon statements impose no cross-budget constraint other than the exponent. Each preimage is an interval. For each budget choose a feasible law at the upper endpoint for $p_2$. It remains feasible for every smaller exponent by nesting. Its horizon excess is at most $e$ throughout the indicated interval. Independent copies within and across budgets give identical data laws for all those exponents. The inequality follows by integrating the derivative estimate in Proposition~\ref{sensitivity}.
\end{proof}

In particular a second budget $b>x$ gives linear width at most $e/[A_b(c_b-c_x)]$ for candidates up to $c_x$. Even without this prior restriction, a bracket lying strictly below $H(b)$ can exclude the upper plateau. At the largest budget $b_m$ the common plateau $[c_{b_m},P)$ persists: the deterministic optimizers at all cap horizons are feasible and optimal throughout it. If brackets are random, simultaneous coverage of their intersection follows by summing their failure probabilities. No independence of the brackets is required.

\newpage
\begin{theorem}[Spacing law]\label{spacinglaw}
Fix $x\in(0,1)$, set $c=c_x$, and take $x<b<1$. Consider the synthetic brackets
\[
 I_j=[h_j(c)-e,h_j(c)],\qquad j=x,b .
\]
Write $w_b(e)$ for the diameter of their joint identified set. For fixed $b$,
\[
 w_b(e)\sim e/h_b'(c) \quad(e\downarrow0).
\]
For $b=b(e)>x$ tending to $x$, put $G=c_b-c$ and $B_x=C_c/p_*'(x)^2$, where $C_c$ is the coefficient in Proposition~\ref{orders} at the first switch. Then
\[
 w_b(e)\sim \frac{e/B_x}{\sqrt{G^2+e/B_x}+G}.
\]
\end{theorem}
\begin{proof}
The second upper endpoint is strictly below its cap and excludes precisely the exponents above $c$. Define $v_j$ by $h_j(c)-h_j(c-v_j)=e$. For small $e$ these positive roots exist, and the intersection is $[c-\min(v_x,v_b),c]$. Section~\ref{identify} gives $v_x\sim\sqrt{e/B_x}$. For fixed $b$, the positive derivative at $c$ gives $v_b\sim e/h_b'(c)$.

For moving $b$, Theorem~\ref{finite} gives $v_b\to0$ since $A_b$ stays bounded below near $x$ (apply the bound to the second bracket alone). The smooth mixed continuation from Proposition~\ref{orders} has a zero first derivative at each switch. Taylor expansion of its exponent derivative gives
\[
 h_b'(c_b-t)=2B_b t+O(t^2),\qquad
 B_b=C_{c_b}/p_*'(b)^2\longrightarrow B_x>0 .
\]
The remainder is uniform near $x$ by joint smoothness on a compact neighborhood of the switch. Integrating for $G\le t\le G+v_b$ yields $e=(B_x+o(1))v_b(2G+v_b)$. The positive root gives the stated equivalent for $v_b$. Its leading expression is at most $\sqrt{e/B_x}$, so taking the minimum preserves the equivalent.
\end{proof}

\newpage
\paragraph{Consequences for design.}
For $G=O(\sqrt e)$ the width remains of order $\sqrt e$. When $G\to0$ but $G/\sqrt e\to\infty$, the width is asymptotic to $e/(2B_xG)$. Since $p_*'(x)>0$, one may equivalently compare the budget separation $b-x$ with $\sqrt e$ for fixed interior $x$. These claims describe the displayed bracket family. They do not give a global linear rate over all exponents. For any fixed finite design the square-root obstruction just below the largest threshold still holds. Indeed, for the largest budget use the bracket $[H(b_m)-2e,H(b_m)-e]$. For all smaller budgets take brackets ending at their caps. For small $e$ the entire inverse interval of the largest bracket lies above all smaller thresholds, so none of the smaller brackets shortens it.

\paragraph{A lower bound even with observations.}
In the spacing experiment Theorem~\ref{finite} applies to both endpoints of the identified set. Under the common law, every uniformly valid $1-\alpha$ confidence set must have diameter at least $w_b(e)$ with probability at least $1-2\alpha$, by the argument of Proposition~\ref{common}. Thus the bracket diameter is a sharp worst-case benchmark with this observation protocol. This does not impose an experimental coupling between the two controls.

\begin{prop}[Interior design]\label{interior}
At the reference exponent $c=c_x$, the function $b\mapsto h_b'(c)$ is positive on $(x,1)$ and has a positive maximum attained in the interior.
\end{prop}
\begin{proof}
It is continuous inside by the mixed equations, tends to zero at $x$ by the switch expansion and is positive by Section~\ref{massinverse}. As $b\uparrow1$ the smaller displacement is bounded above by $x+k(1-x)<1$ and below by $x$. The formula $W=(b^p-a^p)/(1-a^p)$ therefore has $W_p\to0$ uniformly over these contacts at $p=c$, holding $a$ fixed. The factor $L_*/\bar D$ stays bounded, so $h_b'(c)\to0$. Extend by zero at both ends and use compactness.
\end{proof}
Consequently the largest possible second budget need not yield the most precise inversion. The proposition optimizes the leading linear coefficient and does not assert uniqueness of the maximizing budget.

\newpage
\subsection*{Quartic comparison at a common reference exponent}
Use $x=.6$ and $c=p_*(.6)$, enclosed between $2.0594214112771006$ and $2.0594214112771009$. With the brackets in Theorem~\ref{spacinglaw}, the table shows upper bounds on widths. The first column of results refers to the truncated exponent $\min(p,c)$ for the first budget alone. Its untruncated set includes the entire plateau above $c$. Both paired columns refer to the original exponent.
\begin{center}
\begin{tabular}{rccc}
$e$ & First, truncated & $b=.6+10\sqrt e$ & $b=.8$\\ \hline
$10^{-8}$ & $7.2980\cdot10^{-4}$ & $6.7873\cdot10^{-4}$ & $4.4737\cdot10^{-5}$\\
$10^{-10}$ & $7.2938\cdot10^{-5}$ & $6.7780\cdot10^{-5}$ & $4.4831\cdot10^{-7}$\\
$10^{-12}$ & $7.2934\cdot10^{-6}$ & $6.7770\cdot10^{-6}$ & $4.4832\cdot10^{-9}$
\end{tabular}
\end{center}
The joint width equals the second-budget width in all six comparisons. The gain comes from access to a budget on the mixed branch. The first bracket contributes no further narrowing in these cases.

For $e=10^{-10}$, the following enclosures compare seven fixed second budgets. Each entry is rounded outwards in units of $10^{-7}$.
\begin{center}
\begin{tabular}{rcc}
$b$ & Lower & Upper\\ \hline
.65 & 11.0256 & 11.0257\\
.70 & 6.2672 & 6.2673\\
.75 & 4.8929 & 4.8930\\
.80 & 4.4830 & 4.4831\\
.85 & 4.6795 & 4.6796\\
.90 & 5.7310 & 5.7311\\
.95 & 9.6364 & 9.6365
\end{tabular}
\end{center}
The smallest width on this grid is at $.80$. The reference threshold is bracketed at the cap by the contact equation. At each second budget the reduced residual brackets $h_b(c)$ and then the inverse at $h_b(c)-e$. The final residual signs are rechecked at the rounded width bounds. These synthetic comparisons hold the absolute horizon tolerance fixed and do not compare the costs of obtaining the brackets.
\newpage
\section{Minimax design on an exponent interval}\label{minimax}
Let $K_0=[L_0,U_0]\subset(2,P)$ have positive length. Before observing the common exponent choose a finite nonempty design $\mathcal B$ of budgets. At each budget we receive a guaranteed closed bracket of length at most $e>0$ for $h_b(p)$, with no shared restriction on the locations of the brackets. Our loss is the largest diameter of the compatible subset of $K_0$ over all consistent reports. This is a deterministic criterion. The cost of obtaining a bracket is outside the model.

\begin{theorem}[Worst-case width]\label{width}
With $d_b(p)=h_b'(p)$, extended by zero on the plateau, the loss is
\begin{equation}\label{modulus}
 \Omega_e(\mathcal B)=
 \max_{\substack{L_0\le p\le q\le U_0\\
 \max_{b\in\mathcal B}(h_b(q)-h_b(p))\le e}}(q-p).
\end{equation}
It is attained by a pair of exponents. For any prescribed number of budgets a minimizing design exists, allowing repeated budgets. For fixed $\mathcal B$ put
\[
 m_{\mathcal B}=\min_{p\in K_0}\max_{b\in\mathcal B}d_b(p).
\]
If $m_{\mathcal B}>0$, then $\Omega_e(\mathcal B)\sim e/m_{\mathcal B}$ as $e\downarrow0$. If $m_{\mathcal B}=0$, the ratio $\Omega_e(\mathcal B)/e$ diverges.
\end{theorem}
\begin{proof}
A pair in one compatible set must satisfy the displayed constraints. Conversely take the brackets $[h_b(p),h_b(q)]$ for any feasible pair. Monotonicity gives compatibility of the entire intervening interval, and compactness gives attainment. By Theorem~\ref{finite}, even full laws at these upper endpoints can agree for the two exponents if excess up to $e$ is allowed.

The horizon is jointly continuous in budget and exponent, including the endpoint budgets. This follows from the compact reduced optimization: limits of optimizing laws are feasible, and mixing a feasible law with a small mass at zero gives strict budget slack at a positive budget. At zero use the constant zero displacement for the upper bound. The strict horizon slope then gives continuity of its zero.

\newpage
For fixed design size use ordered tuples in the closed budget cube. The loss is lower semicontinuous: shrink a maximizing nondegenerate interval slightly by increasing its lower end. Every binding increment then decreases strictly, because its lower end lies on the strictly increasing branch. The shrunken interval is feasible for all nearby designs by continuity. Let the shrinkage tend to zero. A minimizer therefore exists. Endpoint budgets convey no information and can be replaced by an interior budget without increasing loss.

Each $d_b$ is continuous, including at its switch by the expansion in Section~\ref{identify}. For $m_{\mathcal B}>0$, feasible lengths tend uniformly to zero: any fixed nontrivial interval has a positive increment for some budget, and compactness precludes a counterexample. Uniform continuity for the finite family gives
\[
 \max_b [h_b(p+w)-h_b(p)]=w(\max_b d_b(p)+o(1))
\]
uniformly for small $w$. This proves the asymptotic upper bound. At a minimizer of the maximum derivative take a one-sided interval of length $e/(m_{\mathcal B}+\epsilon)$ inside $K_0$. For each fixed $\epsilon>0$ this is feasible for sufficiently small $e$, including when the minimizer is the right endpoint and we move left. Let $\epsilon\downarrow0$ to prove both remaining assertions.
\end{proof}

\begin{cor}[A finite-precision comparison]\label{strip}
If $d_{b_0}\ge m_0>0$ throughout $K_0$, then $\Omega_e(\{b_0\})\le e/m_0$. Suppose $d_b\le M_0$ throughout $[U_0-s,U_0]\subset K_0$ for every budget in a menu. Any finite design drawn from that menu has loss at least $\min(s,e/M_0)$, with $e/0=+\infty$.
\end{cor}
\begin{proof}
Integrate the first bound between any compatible pair. For the second, the interval of the specified length ending at $U_0$ satisfies \eqref{modulus} simultaneously at all selected budgets.
\end{proof}
The order of the minimum and maximum in $m_{\mathcal B}$ matters. The budget giving the largest derivative may depend on the exponent. The corollary instead uses a common interval to obtain a lower bound at a specified nonzero precision.

\newpage
\subsection*{A certificate from the dual supporting line}
Take the quartic of Section~\ref{approx}. To compare with the point design in Section~\ref{spacing} we specify
\[
 K_0=[2.04,2.065],\qquad e=10^{-10},\qquad s=8.6\cdot10^{-7}.
\]
These are design inputs. We bound derivatives over intervals, without assuming that sensitivity is monotone in the exponent. At a mixed optimum set $z=b^p$, $r=a^p$ and $\nu=h^2 B(a,h)a^{2-p}/p$. The tangent joins $r$ to 1, so $L_*=\nu(1-r)$. Substituting in Section~\ref{massinverse} gives
\begin{equation}\label{dualrate}
 d_b(p)=\frac{\nu(1-z)[j(z)-j(r)]}{p\bar D},
 \qquad j(t)=\frac{-t\log t}{1-t},\quad j(1)=1 .
\end{equation}
This removes the small denominator in $1-W=(1-z)/(1-r)$.

\paragraph{Enclosing a cell.}
For $b\in[l_0,u_0]$ and $p\in[p_-,p_+]$, enclose $h$ between the exponent-two horizon at $u_0$ and the cap horizon at $l_0$, by monotonicity. Bracket the contact using the signs of $J_p(a^p)$ from Lemma~\ref{contact}. The smallest tangent contact uses $(p_-,h_{\rm high})$ and the largest uses $(p_+,h_{\rm low})$ by \eqref{move}. Here the fixed-horizon contact is computed even if the actual budget lies on the deterministic branch. In this example each corner has opposite signs at $.1$ and $.85$ and the shape and motion bounds hold on the full bracketing rectangle. The contact therefore exists throughout the cell, since its existence condition $p-2<b(1,h)$ is most restrictive at $(p_+,h_{\rm low})$; here $b(1,h)$ denotes the logarithmic kernel derivative of Section~\ref{model}.

For a lower bound, require the entire contact enclosure to be below the budget and evaluate \eqref{dualrate} with $\bar D=D(a,h)+W[D(1,h)-D(a,h)]$. For an upper bound, enclose $\bar D$ by the hull of $D(a,h)$ and $D(1,h)$. Use $1-z\le1-l_0^{p_+}$ and $j(z)\le j(u_0^{p_-})$. Take the maximum of zero and the resulting upper bound to include deterministic laws. The verification subdivides cells until each target inequality holds.

\newpage
\subsection*{Finite and continuous choices in the quartic example}
The following bounds use units of $10^{-4}$ for $d_b$. Lower bounds cover all of $K_0$, and upper bounds cover the common terminal interval $[2.06499914,2.065]$. Cell counts refer to accepted subintervals, not sampled points.
\begin{center}
\begin{tabular}{lrrr}
Budget or range & Lower & Upper & Cells\\ \hline
$.85$ & 1.2100 & & 33\\
$.858$ & 1.2145 & & 41\\
$[0,.848]$ & &1.2144&39\\
$[.848,.867]$ & &1.2200&115\\
$[.867,1]$ & &1.2144&41
\end{tabular}
\end{center}
On the seven-point grid of Section~\ref{spacing}, the upper bounds on the same terminal interval are
\begin{center}
\begin{tabular}{r|rrrrrrr}
$b$&.65&.70&.75&.80&.85&.90&.95\\ \hline
Upper&0&0&.60&1.04&1.22&1.12&.72
\end{tabular}
\end{center}
Corollary~\ref{strip} gives width at most $e/.000121<8.265\cdot10^{-7}$ at $.85$. Every selection omitting $.85$ from that grid has width at least $s$ since $.000112s<e$. Thus $.85$ is the unique single-budget grid minimizer. The point comparison at $.80$ addressed a different objective.

For continuous choices every single-budget minimizer lies in $(.848,.867)$: the common upper bound outside is strictly below the lower derivative bound at $.858$, and $s>e/.00012145$. Let $\Omega_e^*$ be the infimum over all nonempty finite designs in $(0,1)$. The global terminal bound yields
\[
 8.1967\cdot10^{-7}<\frac{e}{.000122}\le\Omega_e^*
 \le\Omega_e(\{.858\})\le\frac{e}{.00012145}<8.234\cdot10^{-7}.
\]
Hence the worst-case width at $.858$ is within $0.46\%$ of this infimum. This is a relative guarantee for the stated horizon precision and prior interval. No uniqueness claim is made for the continuous problem.
\newpage
\section{Allocation under a precision cost}\label{allocation}
Keep $K_0=[L_0,U_0]$ and the deterministic diameter loss of Section~\ref{minimax}. Before receiving any reports, choose finitely many distinct budgets $b$ and assign positive resource shares $w_b$ with $\sum_b w_b\le1$. An unused budget supplies no information. At share $w$, budget $b$ supplies a guaranteed closed horizon bracket of length at most $e_b(w)>0$, nonincreasing in $w$. Bracket locations are otherwise unrestricted.

\begin{theorem}[Concentration of resources]\label{concentrate}
Assume that each available $h_b$ is concave on $K_0$. Define
\[
 T_b(t)=h_b(U_0)-h_b(U_0-t),\quad
 V_b(v)=\max\{0\le t\le U_0-L_0:T_b(t)\le v\}.
\]
The worst compatible diameter at a given allocation is exactly
\[
 \Omega(w)=\min_{b:w_b>0}V_b(e_b(w_b)).
\]
The infimum over all finite allocations equals $\inf_b V_b(e_b(1))$. On a finite menu, or a compact menu with continuous $e_b(1)$ in $b$, a single budget attains the optimum.
\end{theorem}
\begin{proof}
For any length $t$, the smallest increment $h_b(p+t)-h_b(p)$ occurs at $p=U_0-t$, because concavity makes increments nonincreasing in the left endpoint. The same terminal pair therefore works simultaneously for all budgets. Applying the pair argument of Theorem~\ref{width} with individual tolerances gives the formula, including when a terminal portion is flat. For each active budget, $V_b(e_b(w_b))\ge V_b(e_b(1))$. Conversely a one-budget allocation is allowed. On a compact menu lower semicontinuity follows by shortening a maximizing terminal interval at the left: any positive binding increment then decreases strictly. Continuity of horizons and full-share tolerances makes the shorter interval feasible nearby. Compactness gives attainment.
\end{proof}
The same proof only requires a common location minimizing increments of each length. The theorem does not address averaged independent errors, adaptive spending or reports with additional cross-budget constraints.

\newpage
\paragraph{A target-width criterion.}
For $0<t<U_0-L_0$, $V_b(v)\le t$ if and only if $T_b(t)\ge v$ for $v>0$. Indeed, once positive, $T_b$ increases strictly by convexity and $T_b(0)=0$. Consider the illustrative precision law
\begin{equation}\label{cost}
 e_b(w)=e_0\sqrt{C(b)/w},\qquad C(b)>0 .
\end{equation}
The least required share to achieve width at most $t$ is
\[
 \inf_b\frac{e_0^2 C(b)}{T_b(t)^2}
\]
with division by zero giving infinity. Values above one mean the target is unattainable. Equality at the resource limit requires attainment. The result follows by solving the individual inequality and using Theorem~\ref{concentrate}. For a fixed budget with $d_b(U_0)>0$, full-share width is asymptotic to $e_0\sqrt{C(b)}/d_b(U_0)$ as $e_0\downarrow0$.

\paragraph{Checking concavity from the dual line.}
For the quartic on $[2.04,2.065]$, we verify concavity simultaneously for every $0<b<1$. On the plateau the derivative is zero, and the mixed derivative tends to zero at the switch. It suffices to check $h_b''<0$ wherever mixed. The next formulas give the interval calculation explicitly. Dots denote total derivatives in $p$ along the optimum. Write $h=h_b(p)$, $a$ for the contact, $z=b^p$, $r=a^p$, $W=(z-r)/(1-r)$ and $A_j=j(z)-j(r)$. By \eqref{dualrate},
\[
 \dot h=\frac{\nu(1-z)}{p\bar D}A_j,\qquad
 \frac{p\bar D}{\nu(1-z)}\ddot h
 =\dot A_j+A_j\left(\frac{\dot\nu}{\nu}+\frac{j(z)-1}{p}
                    -\frac{\dot{\bar D}}{\bar D}\right).
\]
Here $-\dot z/(1-z)=j(z)/p$. Equation~\eqref{move} and the slope formula give
\[
 g\dot a=\frac{-\log a}{1-r}-\frac1p-R\dot h,\qquad
 \frac{\dot\nu}{\nu}=(2/h+B_h/B)\dot h-g\dot a-\log a-1/p .
\]
The first equation uses the integrated value of $\Lambda$ at the contact.

\newpage
\paragraph{A bound uniform in the budget.}
Use $0\le R\le .0675(1-a)$ from $J=.09$ and Section~\ref{motion}. With $D_a=h a(2B+hB_h)$, differentiation gives
\[
\begin{aligned}
 \dot r&=r(\log a+p\dot a/a),&
 \dot W&=(\dot z-(1-W)\dot r)/(1-r),\\
 \dot{\bar D}&=(1-W)(D_a(a,h)\dot a+D_h(a,h)\dot h)\\
 &\quad+W D_h(1,h)\dot h+\dot W[D(1,h)-D(a,h)] .
\end{aligned}
\]
In the quartic, for $t=h(1-a)$,
\[
 D_h(a,h)=(1-a)^2(1-t/10-t^2/1000)
 -2(1-a)Y'(h)+(t-200)(.1+h/500).
\]
On the mixed branch $r<z<1$. The following replacements avoid division by $1-z$ near budget one:
\[
\begin{gathered}
 0\le W,z,j(z)\le1,\quad -1/p\le\dot z\le0,\quad
 0\le A_j\le 1-j(r),\\
 \dot A_j\le-j'(r)\dot r,\qquad
 j'(r)=\frac{r-1-\log r}{(1-r)^2}.
\end{gathered}
\]
The derivative bound for $z$ follows from $-z\log z\le1$. The bound for $\dot A_j$ drops $j'(z)\dot z\le0$. Each occurrence of a unit interval is enclosed independently, so this calculation requires no correlation information.

The code encloses all horizons in $[1.456,1.463]$ by endpoint signs. On each exponent cell the corner signs and contact monotonicity of Section~\ref{minimax} enclose the mixed contact. Bisect until $g$ and $\bar D$ have positive lower bounds and the scaled second derivative has a strictly negative upper bound. Twenty cells suffice. The largest recorded upper bound for $p\bar D\ddot h/[\nu(1-z)]$ is below $-1.03$. This proves the required concavity for this example. It is not assumed to follow from the general shape conditions alone.

\newpage
\subsection*{A cost-dependent choice in the quartic}
For a reproducible comparison choose $e_0=10^{-10}$ and
\[
 C(b)=\left(\frac{\max(b,.65)}{.80}\right)^6 .
\]
The rule assigns unit cost at $.80$, a floor below $.65$, and increasing cost at larger budgets. This is a hypothetical cost schedule with no fitted parameters. It specifies guaranteed widths directly, without a distributional interpretation.

Put $s=2\cdot10^{-6}$. On $[U_0-s,U_0]$, the table encloses $10^4 d_b(p)/\sqrt{C(b)}$ by the interval method of Section~\ref{minimax}.
\begin{center}
\begin{tabular}{r|rrrrrrrr}
$b$ & .65 & .70 & .75 & .80 & .82 & .85 & .90 & .95\\ \hline
Lower &0&0&.7094&1.0291&1.0533&1.0092&.7799&.4253\\
Upper &0&0&.7175&1.0344&1.0577&1.0124&.7817&.4260
\end{tabular}
\end{center}
On the original seven-point grid (excluding $.82$), $.80$ uniquely minimizes the single-budget loss. Indeed all competing upper bounds are below its lower bound and $e_0/.00010291<s$. With all resources at $.80$ the worst width is below $9.718\cdot10^{-7}$. Splitting equally between $.80$ and $.85$ gives width above $1.367\cdot10^{-6}$, by integrating their upper bounds with the factor $\sqrt{1/2}$ and applying Theorem~\ref{concentrate}.

Over all budgets the weighted derivative is at most $.00010595$ on the same exponent strip, and at most $.00010531$ outside $(.805,.835)$. The three budget ranges $[0,.805]$, $[.805,.835]$, $[.835,1]$ require 21, 238 and 19 accepted cells. Each upper derivative bound is divided by the smallest cost scale $\sqrt{C}$ on its cell. At $.82$ the weighted derivative exceeds $.00010532$. Thus every single-budget minimizer lies in $(.805,.835)$, and
\[
 \frac{e_0}{.00010595}\le\inf_w\Omega(w)
 \le V_{.82}(e_{.82}(1))\le\frac{e_0}{.00010532}.
\]
The endpoints $0,1$ carry no information. Compactness on the closed menu therefore yields an interior optimum. Using $.82$ alone is within $0.60\%$ of it. The equal-precision comparison in Section~\ref{minimax} uses a different cost assumption.
\newpage
\section{Allocation before costs are known}\label{uncertainty}
Keep the concavity assumption and precision law \eqref{cost}. Fix a finite menu indexed by $i$. The cost vector $C$ belongs to a nonempty set $\mathcal U$ of positive vectors. Choose shares before the vector is revealed. Afterward the reported brackets are guaranteed at their realized precisions. There is no reallocation. We minimize the worst diameter over costs and bracket locations, without a probability distribution on costs.

For a target $0<t<U_0-L_0$ write
\[
 r_i(C,t)=e_0^2 C_i/T_i(t)^2 .
\]
Drop indices with $T_i(t)=0$ for this target. If none remain the required resource is infinite. Otherwise, the least total resource required, allowing totals above one for comparison, is
\begin{equation}\label{cover}
 M(t)=\min_{w\ge0}\left\{\sum_i w_i:
     \text{for every }C\in\mathcal U\text{ some }i
     \text{ satisfies }w_i\ge r_i(C,t)\right\}.
\end{equation}
This follows from Theorem~\ref{concentrate} applied at each cost. If no finite allocation covers the set, put $M(t)=+\infty$. Otherwise the feasible set is closed as an intersection of finite unions of closed half spaces. Intersecting it with a sublevel set of the total resource at any feasible allocation gives a nonempty compact set, so the minimum is attained. A target is achievable with unit resources exactly when $M(t)\le1$. The witnessing budget may change with the realization.

\begin{theorem}[Convex cost uncertainty]\label{convexcost}
For a compact convex $\mathcal U$ and at least one remaining index,
\[
 M(t)=\min_i\max_{C\in\mathcal U}r_i(C,t).
\]
Consequently a single budget attains the optimal worst-case diameter on a finite menu.
\end{theorem}
\begin{proof}
Call the right side $m$. A single budget achieves the target with total $m$. Suppose a proposed allocation has positive total $s<m$. For every active $i$ choose a vector $C^{(i)}$ maximizing its required share. Convexity admits $\bar C=\sum_i(w_i/s)C^{(i)}$. Positivity and linearity in $C$ give
\[
 r_i(\bar C,t)\ge (w_i/s)r_i(C^{(i)},t)\ge w_i m/s>w_i
\]
for every active index. Inactive budgets cannot cover the target either. Zero total also fails. The target equivalence for all interior widths gives equality of the diameter infima, with attainment among finitely many pure choices.
\end{proof}

\newpage
\paragraph{Finite scenarios and a dual bound.}
For finitely many vectors $C^s$, assign each scenario to one witnessing budget. Then
\[
 M(t)=\min_{\sigma}\sum_i\max_{s:\sigma(s)=i}r_i(C^s,t),
\]
with empty maxima set to zero. Indeed each assignment requires precisely the indicated shares, and a feasible allocation induces such an assignment. A nonnegative price $y_s$ per scenario certifies a lower bound $\sum_s y_s$ if
\[
 \sum_{s:r_i(C^s,t)\le v}y_s\le v
 \quad\text{for all }i\text{ and }v\in\{r_i(C^s,t):s\}.
\]
Each possible covered subset in this display gives a column consisting of its incidence vector and cost $v$. The price condition pairs $(-y,1)$ nonnegatively with the cone of these columns. Summing over an assignment proves the bound. We do not assume that fractional covering always gives the exact allocation cost.

\begin{prop}[Two groups with partially mixed shocks]\label{shock}
Partition the menu into two groups with minimum baseline requirements $A=A(t)$ and $B=B(t)$, both finite and positive. Multiply the respective baseline costs by
\[
 1+(\lambda-1)u,\quad 1+(\lambda-1)(1-u),\quad
 u\in[0,\eta]\cup[1-\eta,1],\quad
 0\le\eta\le1/2,\quad\lambda\ge1 .
\]
Then with $k_\eta=1+(\lambda-1)\eta$,
\[
 M(t)=\min\{\lambda A,\lambda B,k_\eta(A+B)\}.
\]
\end{prop}
\begin{proof}
Within each group a minimum-requirement budget can take all the group's shares and cover every scenario previously covered there. Either pure choice suffices at the indicated cost. Alternatively give $k_\eta A$ and $k_\eta B$ to cover the left and right components respectively. Conversely if neither pure requirement is met, the first budget covers an initial segment and the second a terminal segment. If they overlap or touch, they cover the full segment, costing at least $\lambda\min(A,B)$ by Theorem~\ref{convexcost}. Otherwise the open gap must lie between the two components, requiring the stated split shares. For $\lambda=1$ the costs are constant and the formula is immediate.
\end{proof}

\newpage
\subsection*{The transition on the seven-point menu}
Use Section~\ref{allocation}'s quartic, prior, baseline costs and $e_0$. Only the seven budgets $.65,.70,\ldots,.95$ are available. Group one comprises budgets at most $.80$, group two those above $.80$. For $0<t\le2\cdot10^{-6}$ the derivative bounds in Section~\ref{allocation} show by integration that $.80$ and $.85$ attain the two baseline minima and $A(t)<B(t)$. The choice $.82$ from the continuous comparison is outside this menu.

With exclusive shocks ($\eta=0$), let $t_s$ solve $A(t_s)+B(t_s)=1$. The sum is strictly decreasing in this range. Proposition~\ref{shock} gives the switching multiplier
\[
 \lambda_*=\frac1{A(t_s)},\qquad
 2.04205350<\lambda_*<2.04205353 .
\]
Below this value the pure $.80$ allocation attains a smaller width than $t_s$. Above it the optimal width is $t_s$ and a split is necessary. At equality both designs attain $t_s$. For the two exclusive scenarios the dual prices $\min(\lambda A,A+B) A/(A+B)$ and $\min(\lambda A,A+B) B/(A+B)$, respectively, certify the formula: each covers at most its own cheap requirement and the sum is at most either pure cost.

\paragraph{Numerical enclosures at $\lambda=4$.}
The optimal shares are $A(t_s)$ at $.80$ and $B(t_s)$ at $.85$. The first lies in $(.48970312,.48970314)$. The following bounds refer to exponent widths in units of $10^{-6}$.
\begin{center}
\begin{tabular}{lrr}
Allocation & Lower & Upper\\ \hline
Best pure & 1.938012097 & 1.938012099\\
Optimal split & 1.384794378 & 1.384794379\\
Rounded split, 49 and 51 percent & 1.385197322 & 1.385197324
\end{tabular}
\end{center}
The rounded allocation reduces worst width by more than $28.5\%$ relative to the best pure allocation. The script brackets both terminal horizon differences using the dual contact and signed residuals at $U_0$ and $U_0-t$. It checks the sum of shares at both ends of the proposed split bracket. For the pure bracket it checks $4A(t)$ against one. For the rounded design $B(t)$ crosses $.51$ while $A(t)$ is below $.49$ at the upper end.

\newpage
\paragraph{Allowing intermediate shocks.}
Let $t_p$ denote the optimal pure width at $\lambda=4$. Since $4A(t_p)=1$, strict improvement over the pure design occurs exactly when
\[
 (1+3\eta)[A(t_p)+B(t_p)]<1,\quad\text{or}\quad
 \eta<\eta_*=\frac{4/(1+B(t_p)/A(t_p))-1}{3}.
\]
To see necessity and sufficiency, evaluate Proposition~\ref{shock} at $t_p$ and use continuity and strict decrease of each finite requirement near that point. The integral bounds of Section~\ref{allocation} give
\[
 (1.0291/1.0124)^2\le B(t_p)/A(t_p)
 \le(1.0344/1.0092)^2 .
\]
Thus $.3168<\eta_*<.3225$. At $\eta=1/2$ all convex mixtures of the two endpoint cost vectors are admitted, and no split improves on the pure design. At $\eta=0$ the worst cost at each individual budget is unchanged, yet the two endpoint scenarios can be covered separately. The distinction is which costs may occur together.
\newpage
\section{Paying for information before allocation}\label{info}
Keep Section~\ref{uncertainty}'s finite menu, concave horizon curves and square-root precision law. A signal costs a fixed fraction $\kappa$ of the original unit resource. After observing its value $s$, the experimenter allocates the remaining $1-\kappa$ once. No horizon data are obtained in this preliminary step. The signal restricts the cost vector to a known nonempty set $\mathcal U_s$. These sets cover $\mathcal U$ and may overlap. The guarantee is required for every admissible pair $(C,s)$. It is not an expected saving under a prior.

\begin{theorem}[Value of a signal]\label{signal}
Let $M(t;D)$ denote \eqref{cover} restricted to costs in $D$. The measurement resource required after observing the signal, in the worst case, is
\[
 M_{\rm sig}(t)=\sup_s M(t;\mathcal U_s).
\]
A target $t$ is attainable exactly when $\kappa+M_{\rm sig}(t)\le1$. For free perfect information the required resource is
\[
 M_{\rm full}(t)=\sup_{C\in\mathcal U}\min_i r_i(C,t)
 \le M_{\rm sig}(t)\le M(t;\mathcal U).
\]
For a finite menu, at most one signal value per available budget suffices to attain the perfect-information requirement for a fixed target. If $t_0$ is the optimal width without a signal, interior to the range of widths, the largest fee preserving that width is $1-M_{\rm sig}(t_0)$.
\end{theorem}
\begin{proof}
Any policy restricted to the outcome $s$ must cover its entire cost set. If the supremum is infinite, no finite policy suffices. For a finite supremum, choose a minimizing allocation from \eqref{cover} separately for each outcome. Only one such allocation is used. Refining the sets can only reduce the required total. For singleton sets the cheapest budget suffices. To compress perfect information, transmit the index of a minimizing budget for the realized vector at target $t$, breaking ties in a fixed order. Spending the worst-case requirement on that index covers every vector mapped to it. Substitution of $t_0$ proves the fee statement.
\end{proof}
The index rule can depend on the target. Its information cost here is an input, not a claim about how cheaply one can measure costs.

\newpage
\paragraph{A dual certificate for perfect information.}
Suppose $\mathcal U$ is compact and convex, and discard indices with $T_i(t)=0$ as before. Assume at least one index remains. With $\mathcal P$ the simplex of nonnegative weights on the remaining indices,
\begin{equation}\label{infodual}
 M_{\rm full}(t)=\min_{y\in\mathcal P}
   \max_{C\in\mathcal U}\sum_i y_i r_i(C,t).
\end{equation}
Indeed, each weighted average dominates the smallest coordinate. For the reverse inequality put $v=M_{\rm full}(t)$. The compact convex image of $C\mapsto(r_i(C,t))_i$ is disjoint from $v\mathbf 1+\operatorname{int}\mathbb R_+^n$, where $n$ is the number of remaining indices. A separating normal pointing toward the open set belongs to the dual positive cone because the open set is unbounded along each positive coordinate. Normalize the nonzero normal by its coordinate sum. The supremum on the image is at most the infimum on the open set, namely $v$. These dual weights certify the resource bound and need not equal the actual resource shares.

\begin{prop}[One threshold with bounded signal error]\label{thresholdsignal}
In Proposition~\ref{shock} take $\eta=1/2$ and $\lambda>1$. At target $t$ let $0<A=A(t)\le B=B(t)<\infty$. The observed value $s\in[0,1]$ satisfies $|s-u|\le d$, where $0\le d\le1/2$. Put $L=\lambda-1$. Then
\[
 M_d(t)=\min\left\{\lambda A,\,
           \frac{(\lambda+1+2Ld)AB}{A+B}\right\}.
\]
If the second term is strictly smaller, only the comparison of $s$ with
\[
 s_*=\frac{B(\lambda+1+2Ld)/(A+B)-1}{L}-d
\]
is needed. Choose the first group at or below the threshold and the second above it, spending the available measurement resource on the best budget of that group. Otherwise the first group alone suffices.
\end{prop}

\newpage
\begin{proof}
The compatible values of $u$ form a closed interval and their cost vectors form a segment. By Theorem~\ref{convexcost}, at signal $s$ the exact requirement is the smaller of
\[
 F(s)=A[1+L\min(1,s+d)],\qquad
 G(s)=B[1+L\min(1,1-s+d)] .
\]
The first increases weakly and the second decreases weakly. On $[d,1-d]$ both are affine. At $d$, $F(d)\le G(d)$. If $G(1-d)\ge\lambda A$, their minimum achieves $\lambda A$ there. Otherwise they cross at $s_*$ in this interval. Their common value maximizes the minimum, proving the formula. In the crossing case the one-bit reporting rule achieves the bound even if the numerical signal is withheld: every signal on each side has the same preferred group.
\end{proof}

At $d=0$ in the crossing case, the weights $B/(A+B)$ and $A/(A+B)$ on the two group representatives make the weighted requirement independent of $u$. Its value is $(\lambda+1)AB/(A+B)$. The crossing cost vector makes the two requirements equal, giving matching certificates in \eqref{infodual}. For positive $d$, the conditional segment at $s_*$ gives a lower bound even for policies that receive the full numerical signal.

\paragraph{Two exclusive shocks.}
For $\eta=0$ the possible costs correspond to $u=0,1$. A correct binary label selects the cheaper requirement in each state. For $A\le B$,
\[
 M_{\rm full}(t)=\max\{A,\min(\lambda A,B)\}=\min(\lambda A,B).
\]
At the fourfold shock in Section~\ref{uncertainty}, the no-signal optimum $t_s$ satisfies $A(t_s)+B(t_s)=1$ and $B(t_s)<4A(t_s)$. Hence the break-even fee equals $A(t_s)$. If the same ambiguous label is possible in both states, its cost set contains both vectors and the worst-case information saving vanishes. A small probability of such a label does not change this deterministic conclusion.

\newpage
\subsection*{Information prices in the quartic example}
Use the seven-point menu and fourfold shock of Section~\ref{uncertainty}. The two groups are represented by $.80$ and $.85$ throughout the relevant terminal strip. Widths are in units of $10^{-6}$. Improvements compare with the optimal fixed allocation for the same cost set.
\begin{center}
\begin{tabular}{lrrr}
Cost set and signal & Fee & Width & Reduction\\ \hline
Exclusive, none & 0 & 1.384794 & ---\\
Exclusive, exact & 0 & .989256 & 28.56\%\\
Exclusive, exact & 20\% & 1.106013 & 20.13\%\\
Full segment, none & 0 & 1.938012 & ---\\
Full segment, exact & 0 & 1.547897 & 20.13\%\\
Full segment, $d=.1$ & 0 & 1.638127 & 15.47\%
\end{tabular}
\end{center}
For the exclusive case, the break-even fee is approximately $48.97\%$ of total resources. For the full segment the no-signal width $t_p$ satisfies $4A(t_p)=1$. Writing $v=1-5A(t_p)B(t_p)/(A(t_p)+B(t_p))$, the fee limit is
\[
 \kappa_{\max}(d)=\max\{0,v-6(1-v)d/5\},\qquad v\approx .36211644.
\]
\begin{center}
\includegraphics[width=.85\linewidth]{information.pdf}
\end{center}
\noindent\textbf{Figure 2.} On the full cost segment, the fee preserving the fixed design's width falls to zero at $d=5v/[6(1-v)]\approx.4731$.

With free signals, $s_*$ is approximately $.51716635$ at zero error and $.51922935$ at $d=.1$. The code checks the signs of $M_d(t)-(1-\kappa)$ at the two width endpoints and bounds the fee at the separate no-signal bracket. Those thresholds correspond to the optimized free-signal widths. A different target can change the threshold.

\newpage
\section{Choosing signal precision before allocation}\label{precision}
Suppose the experimenter can buy a deterministic error guarantee before observing the signal. On the full segment of Proposition~\ref{thresholdsignal}, write $q=1-2d$ locally for precision. Thus $q=1$ gives exact information. A purchase costs a continuous fee $\kappa(q)\ge0$ in units of the total resource, normalized to one. Skipping the purchase is a separate, free action. After observing $s$, the experimenter allocates the remaining resource.

\begin{theorem}[A supporting line for precision choice]\label{precisionchoice}
Let $\lambda>1$, $L=\lambda-1$. Suppose $0<A(t)\le B(t)<\infty$ are continuous and strictly decreasing on $(0,t_p]$, with $\lambda A(t_p)=1$ and $A(t)\to\infty$ as $t\downarrow0$. Set
\[
 Z(t)=\frac{A(t)B(t)}{A(t)+B(t)},\quad
 D(q)=2\lambda-Lq,\quad
 r_*=\max_{0\le q\le1}\frac{1-\kappa(q)}{D(q)}.
\]
A purchase strictly improves the worst-case width exactly when $r_*>Z(t_p)$. In that case the optimal width is the unique solution of $Z(t_*)=r_*$ on $(0,t_p)$, and every maximizing precision attains it with the threshold of Proposition~\ref{thresholdsignal}. Otherwise skipping is optimal.

For $K=\operatorname{cone}\{(D(q),1-\kappa(q)):0\le q\le1\}$, the smallest $r$ with $(r,-1)\in K^*$ is $r_*$. Its zero pairing identifies all maximizing precisions.
\end{theorem}
\begin{proof}
At every improving target $t<t_p$, the first term $\lambda A(t)$ of the minimum in Proposition~\ref{thresholdsignal} exceeds the full resource. The second term fits precisely when $D(q)Z(t)\le1-\kappa(q)$. Since $1/Z=1/A+1/B$, the function $Z$ is continuous, strictly decreasing and unbounded at zero. Compactness gives a maximizer, proving the width claim.

The convex hull of the generators is compact and has first coordinate at least $\lambda+1$, so its nonnegative multiples form a closed cone. Nonnegative pairing on the generators means $rD(q)\ge1-\kappa(q)$ for every $q$. Division by $D(q)>0$ proves the certificate and its equality condition.
\end{proof}

\newpage
\noindent The ratio separates the choice of precision from the inversion of the horizon curve. For differentiable convex fees an interior contact satisfies $\kappa'(q)=Lr_*$. Conversely, this derivative condition with $r=(1-\kappa(q))/D(q)$ in place of $r_*$ certifies optimality, since $rD+\kappa-1$ is convex with stationary value zero.

\begin{prop}[Two price boundaries]\label{prices}
Consider the illustrative tariff $\kappa(q)=f+cq^2$ with $0\le f<1$ and $c>0$. Write $Z_p=Z(t_p)$, $\Delta=2\lambda Z_p+f-1$ and $S=LZ_p$. Assume $0<2\Delta<S$. Define
\[
 c_E=\frac{L(1-f)}{4\lambda-L},\qquad
 c_B=\frac{S^2}{4\Delta}.
\]
Then $c_E<c_B$. Buy exact information for $c\le c_E$. For $c_E<c<c_B$, buy precision
\[
 q_c=\frac{2\lambda-\sqrt{4\lambda^2-L^2(1-f)/c}}{L}.
\]
At $c=c_B$, buying $q_B=2\Delta/S$ ties skipping. Above $c_B$, skip, allowing an equivalent free zero-precision action if $f=0$.
\end{prop}
\begin{proof}
The derivative of the ratio has the sign of
$L(1-f)-4\lambda cq+Lcq^2$, strictly decreasing on $[0,1]$ and positive at zero. Its value at one gives $c_E$. Above that boundary its unique zero in the interval is the smaller quadratic root displayed above.

By Theorem~\ref{precisionchoice} a strict gain requires
$-\Delta+Sq-cq^2>0$ for some $q$. Zero precision fails. For $q>0$ the derivative of $(Sq-\Delta)/q^2$ is $(2\Delta-Sq)/q^3$, giving a unique maximum $c_B$ at $q_B\in(0,1)$. At this price the maximum ratio equals $Z_p$ at that interior point, so $c_B>c_E$. The second resource term attains the remaining budget at $t_p$. Above $c_B$ it exceeds the remaining budget for all $q$, while the first term is one. If $f=0$, purchasing $q=0$ is also free and equivalent to skipping.
\end{proof}

\newpage
\noindent\textbf{Quartic illustration.}
Keep the full segment, seven budgets and $\lambda=4$ of Section~\ref{info}. We impose a hypothetical setup fee $f=.02$. Interval evaluation at the two endpoints of the no-purchase bracket yields $Z_p\in[.12757671200,.12757671229]$. Thus $c_E=2.94/13$ and
\[
 .90168073517\le c_B\le .90168078570.
\]
At the tie the purchased precision is about $.21223$, costing about $6.06\%$ of total resources. The purchase disappears at a positive precision.
\begin{center}
\includegraphics[width=.92\linewidth]{quality.pdf}
\end{center}
\noindent\textbf{Figure 3.} The solid curve gives the purchased precision that minimizes width. The open region to the right represents skipping. The dot at $c_B$ is the last purchase that matches the no-purchase width.
\begin{center}
\begin{tabular}{cccccc}
$c$ & $q$ & Fee & $s_*$ & Width $\times 10^6$ & Reduction\\ \hline
$.15$ & $1$ & $.17000$ & $.51717$ & $1.699015$ & $12.33\%$\\
$.40$ & $.50771$ & $.12311$ & $.52225$ & $1.881282$ & $2.93\%$\\
$1$ & skip & $0$ & --- & $1.938012$ & $0\%$
\end{tabular}
\end{center}
At $c=.40$, exact information costs $.42$, above the break-even fee of about $.36212$. An error bound $d\approx .24615$ still improves recovery. Maximizing spare resources at $t_p$ would give $S/(2c)\approx .47841$, below the optimum $.50771$ for minimizing width. The interval calculation brackets $t_p$ by testing $4A-1$ and the purchased widths by testing $Z-r_*$ at both endpoints. It also checks $d<s_*<1-d$ in both purchase examples.

\newpage

\section{Committing before the price is known}\label{commit}
Choose a precision or skip before learning $c\in[a,b]$, $0<a<b$, under the tariff of Proposition~\ref{prices}. After the price is revealed the purchase is binding, and the threshold and measurement allocation may adapt. Every cost state and admissible signal remains possible at every price. There is no price distribution.

\begin{prop}[Worst width and the reserve needed to match informed choice]\label{reserve}
The minimum worst width is the informed optimum at $b$, even when precision must be fixed in advance. For the reserve calculation suppose $b<c_B$ under the assumptions of Proposition~\ref{prices}. Write
\[
 V(c)=\max_q\frac{1-f-cq^2}{D(q)},\quad
 Z(t_c)=V(c),\qquad F_c(q)=D(q)V(c)+f+cq^2-1.
\]
A reserve is extra measurement resource, in original budget units, available after the price is revealed. Fees remain fixed. To match the informed width $t_c$ at every price, put
\[
 m=\frac{V(a)-V(b)}{b-a},\quad
 z=\frac{\sqrt{L^2m^2+8\lambda m}-Lm}{2},\quad g=F_a(z).
\]
If $0<z<1$, $F_a'(z)<0<F_b'(z)$ and $\lambda A(t_b)>1+g$, the least uniform reserve over deterministic commitments is $g$, uniquely attained at $z$.
\end{prop}
\begin{proof}
Price $b$ gives a lower bound on the worst width. At any lower price the same action can afford the same measurement policy. This proves the first claim, including the case of skipping.

For a purchase the extra resource required at $t_c$ is exactly
\[
 \min\{\lambda A(t_c)+f+cq^2-1,\ F_c(q)\}
\]
by Proposition~\ref{thresholdsignal}. Both terms are nonnegative by $t_c<t_p$ and the definition of $V$. The first term and the cost of matching by skipping, $\lambda A(t_c)-1$, exceed $g$ because $t_c\le t_b$. As a supremum of affine functions, $V$ is convex and nonincreasing. Thus $F_c(q)$ is convex in price and its maximum occurs at an endpoint. The equation $z^2=mD(z)$ gives $F_a(z)=F_b(z)=g$, proving feasibility throughout the interval.
\newpage
For a matching lower bound take the dual positive-cone weight $(w,1-w)$ with
\[
 w=\frac{F_b'(z)}{F_b'(z)-F_a'(z)}\in(0,1).
\]
Pairing this vector with the two endpoint deficits gives
\[
 w F_a(q)+(1-w)F_b(q)=g+[wa+(1-w)b](q-z)^2.
\]
For every $q\ne z$ at least one endpoint deficit strictly exceeds $g$. At that endpoint the alternative branch also exceeds $g$, proving uniqueness. The weights certify the bound without assigning probabilities to prices.
\end{proof}

\noindent\textbf{Quartic illustration.}
Take $a=.15$, $b=.30$, $f=.02$, $\lambda=4$ with the same menu. The high-price optimum is $q_b\approx .705941$. The reserve optimum is $z\approx .928682$ with $w\approx .378553$. The following widths use the original unit budget, before any reserve is supplied.
\begin{center}
\begin{tabular}{lccc}
Choice & $10^6 t$ at $.15$ & $10^6 t$ at $.30$ & Uniform reserve\\ \hline
Informed & $1.699015$ & $1.842242$ & $0$\\
Minimum worst width & $1.764551$ & $1.842242$ & $7.1194\%$\\
Minimum reserve & $1.713813$ & $1.861150$ & $1.4884\%$
\end{tabular}
\end{center}
Here $4A(t_b)>1+F_a(q_b)$ and $F_a(q_b)>g$. Since $F_b(q_b)=0$, the same endpoint argument gives the exact reserve $F_a(q_b)$ for the high-price commitment. The reserve optimum gives up some high-price accuracy to reduce the funds needed to match informed choice. The reserve measures extra resources. It does not minimize the maximum difference in widths.

\section{Width regret with no additional resources}\label{widthregret}
Keep Section~\ref{commit}'s timing. The loss at price $c$ is now the excess width over $t_c$, the width attainable if the price were known before commitment. Resources stay fixed at one. The following conditions let us control the whole price interval using its endpoints.

\begin{theorem}[Equal endpoint regrets]\label{equalreg}
Assume Proposition~\ref{prices} with $0<a<c_E<b<c_B$. Let
\[
 R_c(q)=\frac{1-f-cq^2}{D(q)},\qquad q_c=\arg\max_{0\le q\le1} R_c(q).
\]
Suppose $R_b(1)>Z(t_p)$ and $Z$ is twice continuously differentiable on $(0,t_p)$ with $Z'<0$ and
\[
 0\le Z Z''\le 2(Z')^2.
\]
On $I=[q_b,1]$ put $W(c,q)=Z^{-1}(R_c(q))$. Then the unique deterministic minimizer of maximum width regret, including the option to skip, is the unique $q_*\in(q_b,1)$ solving
\[
 W(a,q_*)-t_a=W(b,q_*)-t_b=:\delta_*.
\]
\end{theorem}
\begin{proof}
The minimum of $R_b$ on $I$ is at one, so every pair on the rectangle yields width strictly below $t_p$ by Proposition~\ref{thresholdsignal}. For $q<q_b$ the ratio at $a$ is strictly smaller than at $q_b$, so even if the width falls outside this strip the low-price loss is strictly larger than for $q_b$. Skipping also has larger low-price loss.

Write $P=Z^{-1}$ and $R=R_c(q)$. Then $W_c=-P'(R)q^2/D(q)>0$, where the subscript on $W$ denotes partial differentiation. With $\theta=ZZ''/(Z')^2$ evaluated at $W$,
\[
 \partial_q\log W_c=\frac2q+\frac L{D(q)}-\theta\frac{\partial_q R}{R}>0.
\]
Indeed $\partial_q R/R=L/D(q)-2cq/(1-f-cq^2)\le L/D(q)$, and $2/q-L/D(q)>0$ since $D(q)\ge\lambda+1$. Thus a higher precision makes the width more sensitive to price.
\newpage
By differentiation along the informed optimum, $t_c'=W_c(c,q_c)$, including at $c_E$ by matching the one-sided derivatives. The price derivative of regret has the sign of $q-q_c$. Since $q_c$ is nonincreasing, the regret first decreases and then increases, allowing constant pieces or a missing phase. Its maximum is therefore at an endpoint. The low-price loss decreases strictly on $I$ to zero and the high-price loss increases strictly from zero. This proves the crossing claim and excludes all other actions.

For an explicit dual certificate at the crossing define, for $i=a,b$,
\[
 G_i(q)=D(q)Z(t_i+\delta_*)+f+iq^2-1 .
\]
These are resource deficits at the two relaxed targets. They vanish at $q_*$ and their slopes there satisfy $G_a'<0<G_b'$ since $G_i'(q_*)=-D(q_*)\partial_q R_i(q_*)$. Take the dual positive-cone vector $(w,1-w)$ with $w=G_b'/(G_b'-G_a')$ at that point. Then
\[
 wG_a(q)+(1-w)G_b(q)=[wa+(1-w)b](q-q_*)^2.
\]
Every other purchase violates at least one target. The alternative branch $\lambda A$ exceeds one at both targets, so it cannot remove this violation.
\end{proof}

\paragraph{Verifying curvature for the quartic.}
For the two active budgets $.80,.85$ write $X_i(t)=T_i(t)/e_i(1)$ with $e_i(1)$ the full-share tolerance. On $0<t\le 2\cdot10^{-6}$ the verified menu order gives $U=1/Z=\sum_i X_i^2$. For both budgets interval evaluation gives
\[
 0\le X_i''/X_i'=-h_i''/h_i'<1000
\]
at exponent $2.065-t$. We use Section~\ref{allocation}'s differentiated contact formulas with $z$ equal to the actual budget raised to the exponent, $\dot z=z\log(\text{budget})$ and $\dot A_j=j'(z)\dot z-j'(r)\dot r$. The code encloses each budget over the entire strip in one cell.

\newpage
Since $X_i(0)=0$, integrating the logarithmic slope bound gives
$e^{-.002}tX_i'(t)\le X_i(t)\le tX_i'(t)$. Put $J=\sum_i (X_i')^2$. Then
\[
 U\le t^2J,\quad U'\ge 2e^{-.002}tJ,\quad
 0\le U''\le 2(1+.002)J.
\]
Consequently $UU''/(U')^2\le 1.002e^{.004}/2<2$. As $ZZ''/(Z')^2=2-UU''/(U')^2$, this proves the curvature hypothesis throughout the required range. Also $R_b(1)=.136>Z(t_p)$ at $b=.30$.

\paragraph{Fixed-budget comparison.}
Take $[a,b]=[.15,.30]$ and $f=.02$ again. The two losses in each row are differences from the informed width at the corresponding price. All losses are scaled by $10^6$.
\begin{center}
\begin{tabular}{lcccc}
Objective & Precision & Low price & High price & Maximum\\ \hline
Worst width & $.705941$ & $.065536$ & $0$ & $.065536$\\
Reserve & $.928682$ & $.014798$ & $.018908$ & $.018908$\\
Width regret & $.918172$ & $.017037$ & $.017037$ & $.017037$
\end{tabular}
\end{center}
The interval checks give
\[
 .9181717<q_*<.9181720,\qquad
 1.7036975<10^8\delta_*<1.7036985.
\]
At $q=.9181718427$ both endpoint regrets lie in the displayed regret bracket. Their maximum bounds the optimum from above. Their minimum bounds it from below, since moving either way increases one of the losses. At $.9181717$ the low-price loss exceeds the upper bound, and at $.9181720$ the high-price loss does so. These tests use signs of $Z(t)-R_c(q)$ and the informed width enclosures, without solving a rounded equality. The maximum loss falls by about $9.90\%$ relative to the reserve commitment. This percentage concerns the excess width alone.

\newpage
\section{When the informed choice can switch to skipping}\label{crossing}
Now the price interval $[a,b]$ satisfies $c_E<a<c_B<b$ in Proposition~\ref{prices}. The informed width equals $t_c$ for $c<c_B$ and $t_p$ thereafter. A purchase made before the price is known remains binding. We exclude a commitment that cannot pay its fee at some price. Write $d_0=t_p-t_a$ for the maximum regret of skipping and $T=t_p+d_0$.

\begin{theorem}[Price ceiling for a binding purchase]\label{ceiling}
Assume the resource formulas of Proposition~\ref{thresholdsignal} hold through $T$, with $A,B$ positive, continuous and strictly decreasing, $A\le B$, and
\[
 \lambda A(T)>1-f.
\]
Assume the smoothness and curvature conditions of Theorem~\ref{equalreg} on $(0,T]$. For $0\le d\le d_0$ define
\[
 x=Z(t_a+d),\quad y=Z(t_p+d),\quad
 G_i(q)=D(q)z_i+f+iq^2-1,\quad z_a=x,\ z_b=y.
\]
Let $\ell(d)$ be the smaller root of $G_a(q)=0$ (the double root at zero regret). With $q_a$ the informed precision at $a$, set
\[
 v=\frac{2(2\lambda y+f-1)}{Ly},\quad
 Q(d)=\min\{q_a,\max\{\ell(d),v\}\},\qquad
 C(d)=\frac{1-f-D(Q(d))y}{Q(d)^2}.
\]
Then a purchase attains maximum regret at most $d$ exactly when $b\le C(d)$. The ceiling $C$ is continuous and strictly increasing, with $C(0)<c_B$.
\begin{itemize}
\item[$\bullet$] If $b<C(d_0)$, the least maximum regret solves $C(d_*)=b$. The unique optimal precision is $Q(d_*)$.
\item[$\bullet$] At $b=C(d_0)$, buying $Q(d_0)$ ties skipping. Above this price ceiling, skipping alone is optimal.
\end{itemize}
\end{theorem}

\newpage
\begin{proof}
At either endpoint the alternative branch $\lambda A$ exceeds the resource left after any purchase. Thus both inequalities $G_a,G_b\le0$ are necessary. If they hold, the signal branch gives a width $W(c,q)=Z^{-1}(R_c(q))$ throughout $[a,b]$ because $R_c(q)\ge R_b(q)\ge Z(T)$. This width is attainable, and the other branch cannot improve it. Up to $c_B$ the derivative argument in Theorem~\ref{equalreg} applies to this fixed $q$ and the informed choice. The price derivative of the loss has the sign of $q-q_c$. Above $c_B$ the benchmark is constant and $W$ is nondecreasing. Continuity at the switch implies the maximum occurs at $a$ or $b$. Hence the inequalities suffice.

Since $x\ge Z(t_p)$, $G_a(0)>0$ by $\Delta>0$ in Proposition~\ref{prices}. Also $G_a(q_a)\le0$, strictly for $d>0$. This gives $0<\ell(d)\le q_a$. For $q\ge q_a$ the high-price deficit is strictly increasing, since $2aq_a=L Z(t_a)$ and $y<Z(t_a)$. Thus it suffices to search $[\ell(d),q_a]$. The upper price allowed by $G_b(q)\le0$ is
\[
 H_d(q)=\frac{1-f-D(q)y}{q^2},\qquad
 H_d'(q)=\frac{Ly(v-q)}{q^3}.
\]
Its unique maximum on this interval occurs at $Q(d)$. As $d$ grows the interval expands and $H_d$ increases strictly at each fixed precision. The root formula and clipping give continuity. At $d=0$ only $q_a$ qualifies at the low price. It differs from the unique positive precision attaining the informed tie at $c_B$, so $C(0)<c_B$. This proves the assertions, including uniqueness at the binding ceiling.
\end{proof}

\paragraph{Dual certificate.}
At a binding ceiling $b=C(d)>c_B$, $d>0$, set $Q=Q(d)$. We have $Q<q_a$ because $G_b'(q_a)>0$ and $G_a(q_a)<0$. If $Q=\ell(d)$ then $G_a'(Q)<0\le G_b'(Q)$, the latter sign following from $H_d'(Q)\le0$.
\newpage
Choose $w=G_b'(Q)/(G_b'(Q)-G_a'(Q))$ in this case. If $Q>\ell(d)$, then $G_b'(Q)=0$ and we take $w=0$. In both cases the dual positive-cone weight $(w,1-w)$ gives
\[
 wG_a(q)+(1-w)G_b(q)=[wa+(1-w)b](q-Q)^2.
\]
Every other precision violates at least one target. Decreasing the allowed regret strictly increases the weighted deficit even at $Q$. A zero low-price weight explains why equal endpoint losses need not persist.

\paragraph{Quartic example across the switch.}
Keep the same tariff and menu, now with $a=.70$. The low-price informed width lies between $1.925743861$ and $1.925743864$ in units of $10^{-6}$. The no-purchase width gives $T<2\cdot10^{-6}$, and the interval check yields $4A(T)>.98$. Thus the curvature and menu checks of Section~\ref{widthregret} cover the enlarged range. We obtain
\[
 .90168073<c_B<.90168079,\qquad
 1.28391188<C(d_0)<1.28391359.
\]
The first boundary concerns a known price. The second concerns the upper end of an uncertain price interval with its lower end fixed. At the second boundary, skipping and buying precision approximately $.147179$ have equal maximum regret.

\begin{center}
\begin{tabular}{ccccc}
$b$ & Choice & Binding prices & $10^9$ regret & Reduction vs.\ skip\\ \hline
$1.00$ & $q\approx .19993$ & both & $4.1865$ & $65.87\%$\\
$1.20$ & $q\approx .15779$ & high & $10.2717$ & $16.27\%$\\
$1.30$ & skip & low & $12.2682$ & $0\%$
\end{tabular}
\end{center}
The code brackets each purchase loss by comparing $C(d)$ with $b$ on either side. At $1.20$ the high-price constraint alone binds, so $2bQ=Ly$ and $G_b(Q)=0$ give the smaller stationary root from Proposition~\ref{prices}. That precision is optimal among binding purchases even though the informed action at the high price is to skip.

\newpage
\section{Withdrawal after the price is revealed}\label{withdraw}
Keep the assumptions of Theorem~\ref{ceiling}. A reservation fixes the precision before the price is revealed. Before seeing the signal, the experimenter may either pay the quoted fee and proceed or withdraw and pay only a fixed charge $k\in[0,1)$. Withdrawal leaves no signal and resource $1-k$. A reservation has no separate upfront cost. Only the action taken must be affordable. Skipping from the outset remains free. The informed benchmark is unchanged.

\begin{theorem}[Value of withdrawal]\label{withdrawal}
Let $d_B$ be the optimal maximum regret without withdrawal, allowing initial skipping. Withdrawal strictly reduces that regret exactly when
\[
 k< k_*:=1-\lambda A(t_p+d_B).
\]
For $k<k_*$ let $e$ solve $\lambda A(t_p+e)=1-k$. For each $d\in[e,d_B]$ define $h(d)\in[a,c_B]$ by
\[
 t_{h(d)}=t_p+e-d,
\]
using $t_{c_B}=t_p$. Let $\ell(d)$ be as in Theorem~\ref{ceiling}. Set
\[
 y_k=Z(t_p+e),\qquad
 C_k(d)=\max_{\ell(d)\le q\le q_a}\frac{1-f-D(q)y_k}{q^2}.
\]
The optimal maximum regret is the least $d\in[e,d_B]$ such that $h(d)\le C_k(d)$. Use a maximizing precision, proceed up to $h(d)$ and withdraw above it. If the inequality holds at $e$, the optimum is $e$. Otherwise there is a unique crossing in $(e,d_B)$.
\end{theorem}

\begin{proof}
At any target regret $d<d_B$, the largest allowed width is $t_p+d$. For $k\ge k_*$ even this width is unattainable by withdrawal. Hence every price requires a binding purchase, which cannot achieve the target. When $k<k_*$ strict decrease gives a unique $0\le e<d_B$. The same argument excludes $d<e$.

\newpage
The informed width increases continuously and strictly up to $c_B$, since the maximizing precision stays positive and the optimal ratio decreases strictly. For $e\le d\le d_B$ withdrawal meets the target precisely at prices at least $h(d)$. At lower prices the purchase must succeed. If $h(d)>a$, continuity extends its constraint to $h(d)$. The endpoint argument of Theorem~\ref{ceiling} on $[a,h(d)]$ then requires and suffices for
\[
 D(q)Z(t_a+d)+f+aq^2\le1,\qquad
 D(q)y_k+f+h(d)q^2\le1.
\]
At $h(d)=a$ we have $d=d_0$ and $e=0$, and buying $q_a$ at $a$ also meets these constraints. The same restriction to $[\ell(d),q_a]$ applies, proving the test. Indeed, $h(d)\ge a$ and $y_k<Z(t_a)$, so the second deficit has positive derivative at $q_a$ and increases thereafter. The maximizer is the clipped expression in Theorem~\ref{ceiling} with $y_k$ in place of $y$.

The function $h$ decreases strictly, while $C_k$ is continuous and nondecreasing because the feasible interval expands. At $d_B$ the inequality is strict. If $d_B=d_0$, the informed tie precision $q_B$ at $c_B$ strictly meets the low target $t_p$ at $a<c_B$, and $h(d_B)<c_B$. If $d_B<d_0$, a binding optimal purchase meets the low target and, at $h(d_B)$, its regret is strictly below $d_B$: on $[a,c_B]$ the derivative has the sign of $q-q_c$ with $q_c$ strictly decreasing, so no interior maximum is possible. Its value at $c_B$ is strictly below the value at $b$ because the purchased width increases strictly. The interior point $h(d_B)$ therefore has strict slack. This proves strict improvement and the crossing claim.
\end{proof}

\paragraph{Dual lower bound.}
At an interior crossing the two deficits are the left sides of the preceding inequalities minus one. The high deficit has positive derivative at $q_a$ since $h(d)>a$ and $y_k<Z(t_a)$. At the maximizing precision $Q$ the same dual weights as in Section~\ref{crossing}, with $h(d)$ replacing $b$, give the nonnegative sum $[wa+(1-w)h(d)](q-Q)^2$. The high weight is strictly positive. For smaller admissible $d$ the low target tightens and $h(d)$ increases, so every positive precision fails the weighted test. Zero precision fails the low constraint. When $d=e$ is attainable, the lower bound instead comes from the withdrawal cost and the binding optimum.

\newpage
\paragraph{How much is the right to withdraw worth?}
Keep $a=.70$ and the quartic menu. The critical charges as percentages of the original budget are approximately $.431\%$, $1.052\%$ and $1.254\%$ at upper prices $1$, $1.2$ and $1.3$, respectively. In the last case initial skipping was optimal without withdrawal.

For $b=1.2$ the binding optimum has maximum regret about $10.2717\cdot10^{-9}$. Each row gives one optimal reservation policy. Reductions refer to maximum regret relative to this binding optimum.
\begin{center}
\begin{tabular}{ccccc}
Charge & Precision & Proceed through & $10^9$ regret & Reduction\\ \hline
$0$ & $.24461$ & $.88588$ & $.7477$ & $92.72\%$\\
$.2\%$ & $.23$ & $c_B$ & $1.9405$ & $81.11\%$\\
$.5\%$ & $.20$ & $c_B$ & $4.8623$ & $52.66\%$\\
$1\%$ & $.16$ & $c_B$ & $9.7613$ & $4.97\%$
\end{tabular}
\end{center}
For the positive charges the code brackets $e$ and checks both inequalities at $d=e$ for the specified precision. These precisions need not be unique. With free withdrawal the crossing is interior. To compute $h(d)$ put $z=Z(t_p-d)$. At the interior informed optimum, $2h(d)q=Lz$ and $D(q)z+f+h(d)q^2=1$, giving
\[
 h(d)=\frac{L^2z^2}{4(2\lambda z+f-1)}.
\]
Interval tests bracket the crossing between $7.4764\cdot10^{-10}$ and $7.4773\cdot10^{-10}$. Free withdrawal still leaves positive regret because the reservation fixes precision before the price is known. In particular the optimal policy withdraws on part of the price range where an informed buyer would still purchase.

\section{Discussion}
The two dual certificates identify the optimal displacement law. The distinction between a point mass and a window probability matters even at arbitrarily small positive horizon error. With exact endpoint observations one can use the stopping rule in Theorem~\ref{sample}. With a certified tolerance, Theorem~\ref{jointset} instead controls the truncated exponent. The condition $k<1$ is sufficient, and the sampling designs make no minimality claim. The common-law example distinguishes the accuracy of a measured frequency from the precision with which it identifies the constraint. More trials alone cannot resolve ambiguity from a shared feasible law. In the allocation examples the choice of objective changes the recommended precision. Minimizing the worst width protects the highest price. Minimizing regret also accounts for the accuracy forgone at lower prices. Free withdrawal can still leave positive regret because it cannot change the reserved precision. The cost examples specify deterministic guarantees. Their numerical thresholds depend on the menu and cost family and require calibration before experimental use.

\newpage
\appendix
\section{Transfer to the differentiated mixture example}
This appendix records a conditional application to the archived numerical model. None of the preceding proofs or the polynomial example depends on those computations.

The companion research record~\cite{record} follows a coexistence load along an implicit system. Its derivatives in the separation coordinate are denoted by $C_j$. Sections 55--56 isolate a control interval (gap 15) where $F=C_{34}$ and $G=C_{35}$ have crossing zeros. Use $I=[.2508109,.2508113]$ and the two roots $u,v$ from Section 55, with $1.355\cdot10^{-8}<u<v<1.36\cdot10^{-8}$. Conditional on the enclosures in Sections 55, 57 and 59, the hypotheses here can be checked directly:
\[
\begin{array}{lll}
 L=10^{76},&m=2\cdot10^{82},& K=2.10\cdot10^{82},\\
 A=4\cdot10^{79},& B_0=3\cdot10^{82},&D_0>2.66\cdot10^{79},\\
 l=2.8\cdot10^{-6},&M=3\cdot10^{-6},&c=6.3\cdot10^{-12}.
\end{array}
\]
The stronger absolute bound $|B_{aa}|/B\le c$ gives $(ab)_a\ge l-c-M^2>0$. Section 59 gives $207<b_h<210$. With $J=210$ we obtain $\gamma>9\cdot10^{-7}$, $V<1.6\cdot10^{-13}$ and $k<4\cdot10^{-5}$. This identifies which numerical inputs are needed for Theorem~\ref{main}. Strict unimodality of the quadratic coefficient in that example requires further derivative estimates in Sections 60--61. It is not asserted for the whole class.

Section 64.4 of the record uses a finer exponent grid and allows jumps between stages. At $\alpha=.05$ the four-stage design targets width $10^{-6}$ with at most 204 trials in that model. Both the hypotheses and the reported widths differ from those of the cubic illustration.

\section*{Methods and reproducibility}
OpenAI's ChatGPT and Codex were used extensively to develop the mathematical arguments, draft and revise proofs, search the literature, prepare the manuscript and write and run verification code. The computational checks use Python, Arb interval arithmetic through python-flint, exact rational arithmetic and symbolic algebra in SymPy. The accompanying code and reference outputs cover the examples in the main text. The checks do not constitute a formal verification of the proofs. The separate research record cited in Appendix A supplies the numerical premises of that conditional example.

\end{document}